\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=0pt,noheadfoot]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage{microtype,graphicx,xcolor}
\definecolor{ink}{HTML}{0E5A5C}
\definecolor{pine}{HTML}{1C7672}
\definecolor{rust}{HTML}{C44E2B}
\definecolor{bluecurve}{HTML}{2D5FA3}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Bang's conjecture is true},pdfauthor={}]{hyperref}
\newlength{\measure}
\newcommand{\TitleText}{Bang's conjecture is true}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\zeroword}{\mathbf{0}}
\newcommand{\ink}[1]{\textcolor{ink}{#1}}

\newcommand{\Mark}[2][14.091]{\raisebox{#1bp}[0pt][0pt]{\hypertarget{#2}{}}}
\newcommand{\Sec}[1]{\hyperlink{sec#1}{#1}}
\newcommand{\Fig}[1]{\hyperlink{fig#1}{#1}}
\newcommand{\Th}[1]{\hyperlink{thm#1}{#1}}
\newcommand{\Eq}[1]{\mbox{(\hyperlink{eq#1}{#1})}}
\newcommand{\Cite}[1]{[\mbox{\hyperlink{bib#1}{#1}}]}

\newcommand{\AtPoint}[3]{\put(0,0){\kern#1bp\raise-#2bp\hbox{#3}}}
\newcommand{\Block}[4]{%
  \AtPoint{#1}{#2}{\vtop{\hsize=#3\relax\linewidth=\hsize
    \parindent=1.6em\noindent\ignorespaces#4\par}}}
\newcommand{\Text}[2]{\Block{72.284}{#1}{\measure}{#2}}
\newcommand{\Narrow}[2]{\Block{99.556}{#1}{\dimexpr\measure-5em\relax}{\small #2}}
\newcommand{\Center}[2]{\AtPoint{72.284}{#1}{\makebox[\measure][c]{#2}}}
\newcommand{\Display}[2]{\Center{#1}{$\displaystyle #2$}}
\newcommand{\Equation}[4][0]{\Center{#2}{%
  \rlap{\kern#1bp\Mark{eq#3}}$\displaystyle #4$}%
  \AtPoint{73.375}{#2}{\makebox[\measure][r]{(#3)}}}
\newcommand{\Heading}[4][15.563]{\AtPoint{72.284}{#2}{%
  \raisebox{#1bp}[0pt][0pt]{\hypertarget{sec#3}{}\pdfbookmark[1]{#4}{section#3}}%
  \Large\bfseries\color{ink}#3\hspace{.7em}#4}}
\newcommand{\Subheading}[4][11.418]{\AtPoint{72.284}{#2}{%
  \raisebox{#1bp}[0pt][0pt]{\hypertarget{sec#3}{}\pdfbookmark[2]{#4}{section#3}}%
  \large\bfseries\color{ink}#3\hspace{.7em}#4}}
\newcommand{\Lead}[1]{\hspace*{0pt}\textbf{#1.}\quad}
\newcommand{\Named}[3]{\Mark{thm#2}\ink{\textbf{#1~#2} (#3)\textbf{.}}\enspace\itshape}
\newcommand{\Step}[2][.85em]{\ink{\textbf{#2.}}\hspace{#1}}
\newcommand{\Indent}{\hspace*{1.552em}}
\newcommand{\Bullet}[2]{\Block{89.74}{#1}{\dimexpr\measure-1.6em\relax}{\llap{\textbullet\hspace{.5em}}#2}}
\newcommand{\Carry}{\parfillskip=0pt}
\newcommand{\TheoremHead}[3]{\Mark{thm#2}\ink{\textbf{#1~#2#3.}}\enspace\itshape}
\newcommand{\Caption}[3]{\Text{#1}{\small\textbf{Figure~#2:} #3}}
\newcommand{\Finish}[1]{\AtPoint{72.284}{#1}{\makebox[\measure][r]{\qedsymbol}}}

\newcommand{\Page}[1]{%
  \noindent\begin{picture}(0,0)%
  \AtPoint{72.284}{49.655}{\small\makebox[\measure][l]{%
    \ifnum\value{page}=1 \textsc{Convex geometry}\hfill\textsc{12 December 2026}%
    \else \textsc{\TitleText}\hfill#1\fi}}%
  \ifnum\value{page}>1 \AtPoint{72.284}{53.540}{\rule{450.708bp}{.3pt}}\fi}
\newcommand{\EndPage}{\Center{807.156}{\ifnum\value{page}>1 \small\fi\thepage\ifnum\value{page}>9 \kern.5bp\fi}%
  \end{picture}\par\newpage}

\newcommand{\Diagram}[2]{\AtPoint{72.284}{#2}{\hypertarget{fig#1}{}}%
  \csname artwork#1\endcsname}
\newcommand{\Fact}[3]{\Block{105.594}{#1}{408.09bp}{\llap{(#2)\hspace{.5em}}#3}}
\newcommand{\ListText}[3]{\Block{105.011}{#1}{417.98bp}{\llap{(#2)\hspace{.5em}}#3}}
\newcommand{\ListDisplay}[2]{\AtPoint{105.011}{#1}{\makebox[417.98bp][c]{$\displaystyle #2$}}}
\newcommand{\Proof}{\hspace*{0pt}\mbox{\itshape Proof.}\enspace}
\newcommand{\FaceRow}[4]{%
  \AtPoint{134.318}{#1}{\llap{$#2$\hspace{.278em}}$\displaystyle =#3$}%
  \AtPoint{292.74}{#1}{#4}}
\newcommand{\Part}[3]{\Block{96.28}{#1}{426.71bp}{%
  \llap{(#2)\hspace{.5em}}\itshape #3}}
\newcommand{\NotationRow}[4]{%
  \AtPoint{75.361}{#1}{\small #2}%
  \AtPoint{131.374}{#1}{\small #3}%
  \AtPoint{487.854}{#1}{\small\vrule width0pt height9.76bp depth3.91bp #4}}
\newcommand{\Reference}[4][14.097]{%
  \AtPoint{72.284}{#2}{\small\Mark[#1]{bib#3}\kern1.103bp[#3]}%
  \Block{90.463}{#2}{432.529bp}{\small\hspace*{0pt}#4}}

\makeatletter
\newcommand{\FigureGray}[1]{\def\current@color{#1 #1 #1 rg #1 #1 #1 RG}\set@color}
\makeatother
\immediate\pdfobj stream attr{
 /Domain [0 100.00128 0 100.00128] /FunctionType 4 /Range [0 1 0 1 0 1]
}{{ 25 sub 50 div exch 25 sub 50 div 2 copy neg 1 add exch neg 1 add 3 1 roll 2 copy exch 5 2
roll 6 copy 6 copy 0.4802 mul exch 1.0 mul add mul 4 1 roll 1.0 mul exch 1.0 mul add mul add
13 1 roll 0.64412 mul exch 1.0 mul add mul 4 1 roll 1.0 mul exch 1.0 mul add mul add 7 1
roll 0.64842 mul exch 1.0 mul add mul 4 1 roll 1.0 mul exch 1.0 mul add mul add }}
\edef\CornerShadeFunction{\the\pdflastobj}
\edef\DrawingResources{%
  /ExtGState << /pgf@CA.7 << /CA .7 >> /pgf@CA.8 << /CA .8 >>
     /pgf@ca.6 << /ca .6 >> /pgf@ca.7 << /ca .7 >> /pgf@ca.8 << /ca .8 >> >>
  /Shading <<
/PlankShade1 <</ColorSpace/DeviceRGB/Coords[0 0 0 100.00128]/Domain[0
100.00128]/Extend[false false]/Function<</Bounds[25.00032 50.00064 75.00096]/Domain[0
100.00128]/Encode[0 1 0 1 0 1 0 1]/FunctionType 3/Functions[<</C0[.5747 .70882
.71236]/C1[.5747 .70882 .71236]/Domain[0 100.00128]/FunctionType 2/N 1>><</C0[.5747 .70882
.71236]/C1[.78735 .8544 .85617]/Domain[0 100.00128]/FunctionType 2/N 1>><</C0[.78735 .8544
.85617]/C1[1 1 1]/Domain[0 100.00128]/FunctionType 2/N 1>><</C0[1 1 1]/C1[1 1 1]/Domain[0
100.00128]/FunctionType 2/N 1>>]>>/ShadingType 2>>
/PlankShade2 <</ColorSpace/DeviceRGB/Coords[0 0 0 100.00128]/Domain[0
100.00128]/Extend[false false]/Function<</Bounds[25.00032 50.00064 75.00096]/Domain[0
100.00128]/Encode[0 1 0 1 0 1 0 1]/FunctionType 3/Functions[<</C0[1 1 1]/C1[1 1 1]/Domain[0
100.00128]/FunctionType 2/N 1>><</C0[1 1 1]/C1[.78735 .8544 .85617]/Domain[0
100.00128]/FunctionType 2/N 1>><</C0[.78735 .8544 .85617]/C1[.5747 .70882 .71236]/Domain[0
100.00128]/FunctionType 2/N 1>><</C0[.5747 .70882 .71236]/C1[.5747 .70882 .71236]/Domain[0
100.00128]/FunctionType 2/N 1>>]>>/ShadingType 2>>
/PlankShade3 <</ColorSpace/DeviceRGB/Domain[0 100.00128 0 100.00128]/Function
\CornerShadeFunction\space 0 R/Matrix[1 0 0 1 0 0]/ShadingType 1>>
  >>}
\expandafter\pdfpageresources\expandafter{\DrawingResources}
\newcommand{\factsframe}{\pdfliteral page{%
q 1 0 0 1 72.284 93.797 cm q 0 G 0 g 0.3985 w q 0.4802 0.64412 0.64842 rg 0.0 2.49069 m 0.0
107.22942 l 0.0 108.605 1.1151 109.72011 2.49069 109.72011 c 448.2236 109.72011 l 449.59918
109.72011 450.7143 108.605 450.7143 107.22942 c 450.7143 2.49069 l 450.7143 1.1151 449.59918
0.0 448.2236 0.0 c 2.49069 0.0 l 1.1151 0.0 0.0 1.1151 0.0 2.49069 c h f Q q 0.96219 0.97412
0.97443 rg 0.49814 2.49069 m 0.49814 107.22942 l 0.49814 108.32988 1.39021 109.22197 2.49069
109.22197 c 448.2236 109.22197 l 449.32408 109.22197 450.21616 108.32988 450.21616 107.22942
c 450.21616 2.49069 l 450.21616 1.39021 449.32408 0.49814 448.2236 0.49814 c 2.49069 0.49814
l 1.39021 0.49814 0.49814 1.39021 0.49814 2.49069 c h f Q Q Q}}

\expandafter\def\csname artwork1\endcsname{%
  \csname paths1\endcsname%
  \AtPoint{219.909}{706.536}{\footnotesize $u-\ell$}%
  \AtPoint{173.100}{723.998}{\footnotesize $\max_K f-\min_K f$}%
  \AtPoint{201.794}{636.892}{\footnotesize \color{pine}$P$}%
  \AtPoint{177.746}{678.845}{\footnotesize $K$}%
  \AtPoint{145.636}{634.037}{\small (a)}%
  \AtPoint{355.178}{643.067}{\footnotesize \color{pine}$P_1$}%
  \AtPoint{391.873}{632.650}{\footnotesize \color{pine}$P_2$}%
  \AtPoint{427.994}{646.003}{\footnotesize \color{pine}$P_3$}%
  \AtPoint{362.565}{674.763}{\footnotesize $K$}%
  \AtPoint{318.852}{634.037}{\small (b)}%
}

\newcommand{\WideLabel}[3]{\AtPoint{#1}{#2}{\footnotesize
  \scalebox{1.02}[1]{\spaceskip=.327em\relax#3}}}
\expandafter\def\csname artwork2\endcsname{%
  \csname paths2\endcsname
  \WideLabel{91.502}{191.597}{\textbf{Proposition~\Th{3}} (log-concavity)}%
  \WideLabel{91.474}{202.994}{one inequality for each word}%
  \WideLabel{98.274}{230.148}{\textbf{Proposition~\Th{4}} (one plank)}%
  \WideLabel{91.940}{241.545}{rules along lines of the array}%
  \WideLabel{274.431}{206.241}{\textbf{Proposition~\Th{5}}}%
  \WideLabel{277.160}{217.638}{sum over all}%
  \WideLabel{283.935}{229.035}{3}%
  \AtPoint{288.508}{225.781}{\footnotesize $\scriptstyle n$}%
  \WideLabel{296.047}{229.035}{words}%
  \AtPoint{414.516}{216.446}{\footnotesize
    $\scalebox{1.02}[1]{1}\kern.09bp+\kern.09bp\sum_\omega
    \dfrac{1}{W_\omega}\hspace{3.438bp}\ge\hspace{3.438bp}\dfrac{1}{\sum_i p_i}$}%
  \WideLabel{100.051}{268.992}{\textbf{Proposition~\Th{2}} (the cover)}%
  \WideLabel{95.885}{280.389}{complete words:}%
  \AtPoint{167.888}{280.389}{\footnotesize $W_\omega\kern.817bp\to\kern.817bp\infty$}%
  \WideLabel{413.234}{274.706}{\textbf{Theorem~\Th{1}}}%
  \AtPoint{467.368}{274.706}{\footnotesize $\sum_i p_i\kern.25bp\ge\kern.25bp\scalebox{1.02}[1]{1}$}%
  \AtPoint{359.125}{210.369}{\footnotesize Lemma~\Th{6}}%
  \AtPoint{356.224}{225.118}{\footnotesize choice of $g$}%
  \AtPoint{462.538}{249.732}{\footnotesize $T\to\infty$}%
}

\expandafter\def\csname artwork3\endcsname{%
  \csname paths3\endcsname%
  \AtPoint{109.944}{77.205}{\footnotesize $\theta_i$}%
  \AtPoint{87.296}{162.499}{\footnotesize $-t_{i,-}$}%
  \AtPoint{103.688}{151.143}{\footnotesize $0$}%
  \AtPoint{103.688}{135.097}{\footnotesize $1$}%
  \AtPoint{79.326}{98.102}{\footnotesize $1+t_{i,+}$}%
  \AtPoint{262.550}{156.170}{\footnotesize $t_{i,-}$}%
  \AtPoint{262.550}{143.176}{\footnotesize $1$}%
  \AtPoint{262.550}{115.508}{\footnotesize $t_{i,+}$}%
  \AtPoint{290.475}{130.613}{\footnotesize $\dfrac1{p_i}$}%
  \AtPoint{217.821}{114.193}{\footnotesize $z$}%
  \AtPoint{180.665}{124.331}{\footnotesize \color{rust}$Y_{i,+}(z)$}%
  \AtPoint{147.255}{142.202}{\footnotesize \color{pine}$P_i$}%
  \AtPoint{164.032}{117.032}{\footnotesize $K$}%
  \AtPoint{77.922}{81.438}{\small (a)}%
  \AtPoint{510.537}{123.895}{\footnotesize $\theta_i$}%
  \AtPoint{353.181}{112.893}{\footnotesize $t_{i,-}$}%
  \AtPoint{495.011}{95.034}{\footnotesize $t_{i,+}$}%
  \AtPoint{395.347}{103.778}{\footnotesize \FigureGray{0.24706}$Y_{i,0}=1$}%
  \AtPoint{494.479}{161.627}{\footnotesize \color{bluecurve}$Y_{i,-}$}%
  \AtPoint{351.705}{147.595}{\footnotesize \color{rust}$Y_{i,+}$}%
  \AtPoint{393.512}{175.006}{\footnotesize $0$}%
  \AtPoint{422.709}{175.140}{\footnotesize $1$}%
  \AtPoint{399.010}{80.881}{\footnotesize \color{pine}plank}%
  \AtPoint{389.777}{193.865}{\footnotesize the values of $\theta_i$ on $K$}%
  \AtPoint{335.667}{80.162}{\small (b)}%
}

\expandafter\def\csname artwork4\endcsname{%
  \csname paths4\endcsname%
  \AtPoint{125.263}{77.290}{\footnotesize $(-,+)$}%
  \AtPoint{190.460}{77.290}{\footnotesize $(0,+)$}%
  \AtPoint{255.657}{77.290}{\footnotesize $(+,+)$}%
  \AtPoint{125.263}{132.565}{\footnotesize $(-,0)$}%
  \AtPoint{190.460}{132.565}{\footnotesize $(0,0)$}%
  \AtPoint{255.657}{132.565}{\footnotesize $(+,0)$}%
  \AtPoint{125.263}{187.841}{\footnotesize $(-,-)$}%
  \AtPoint{190.460}{187.841}{\footnotesize $(0,-)$}%
  \AtPoint{255.657}{187.841}{\footnotesize $(+,-)$}%
  \AtPoint{140.901}{242.692}{\footnotesize $\sigma_1=-$}%
  \AtPoint{207.600}{243.374}{\footnotesize $\sigma_1=0$}%
  \AtPoint{271.295}{242.692}{\footnotesize $\sigma_1=+$}%
  \AtPoint{90.198}{207.638}{\footnotesize $\sigma_2=-$}%
  \AtPoint{93.202}{152.703}{\footnotesize $\sigma_2=0$}%
  \AtPoint{90.198}{97.087}{\footnotesize $\sigma_2=+$}%
  \AtPoint{354.597}{78.517}{\footnotesize the zero word: $W_{\zeroword}=1$}%
  \AtPoint{354.597}{96.501}{\footnotesize complete words: $W_\omega\to\infty$ for a cover}%
  \AtPoint{354.597}{116.090}{\footnotesize intermediate words}%
  \AtPoint{336.172}{136.709}{\footnotesize Rows are $1$-lines, columns are $2$-lines.}%
  \AtPoint{358.849}{163.106}{\footnotesize a sign: side of length $T$}%
  \AtPoint{367.353}{190.396}{\footnotesize a zero: side $[0,\infty)$,}%
  \AtPoint{367.353}{203.047}{\footnotesize with the factor $e^{-x_i}$}%
}

\expandafter\def\csname artwork5\endcsname{%
  \csname paths5\endcsname%
  \AtPoint{215.336}{133.427}{\footnotesize $y_1$}%
  \AtPoint{156.131}{75.161}{\footnotesize $y_2$}%
  \AtPoint{167.308}{99.132}{\footnotesize \color{rust}$q$}%
  \AtPoint{174.883}{124.120}{\footnotesize $(0,\infty)^n$}%
  \AtPoint{146.371}{152.070}{\footnotesize $S_\omega$}%
  \AtPoint{104.360}{97.611}{\footnotesize \color{ink}$q\cdot y=0$}%
  \AtPoint{95.992}{82.693}{\small (a)}%
  \AtPoint{446.077}{179.108}{\footnotesize $x_1$}%
  \AtPoint{337.472}{75.352}{\footnotesize $x_2$}%
  \AtPoint{423.917}{187.889}{\footnotesize $T$}%
  \AtPoint{332.025}{95.893}{\footnotesize $T$}%
  \AtPoint{333.576}{187.812}{\footnotesize $0$}%
  \AtPoint{444.920}{121.150}{\footnotesize \color{rust}ray through $q$}%
  \AtPoint{343.629}{169.853}{\footnotesize $U_0$}%
  \AtPoint{361.147}{159.631}{\footnotesize $U_1$}%
  \AtPoint{378.155}{149.478}{\footnotesize $U_2$}%
  \AtPoint{352.533}{104.503}{\footnotesize the box $[0,T]^n$}%
  \AtPoint{313.711}{85.101}{\small (b)}%
}

\expandafter\def\csname artwork6\endcsname{%
  \csname paths6\endcsname%
  \AtPoint{195.857}{267.310}{\footnotesize $a$}%
  \AtPoint{221.130}{228.981}{\footnotesize $F_\sigma(a)$}%
  \AtPoint{171.601}{261.210}{\footnotesize \rotatebox[origin=Bl]{90}{$\approx A_1 a_1-\frac12 B_1 a_1^2$}}%
  \AtPoint{198.386}{284.860}{\footnotesize $\approx A_2 a_2-\frac12 B_2 a_2^2$}%
  \AtPoint{98.805}{320.712}{\footnotesize $\approx A_{12}\,a_1 a_2$}%
  \AtPoint{147.288}{208.170}{\footnotesize \color{rust}$A_1$}%
  \AtPoint{244.449}{303.837}{\footnotesize \color{rust}$A_2$}%
  \AtPoint{173.328}{177.773}{\footnotesize $a_1$}%
  \AtPoint{276.341}{283.413}{\footnotesize $a_2$}%
  \AtPoint{264.062}{303.720}{\footnotesize $T$}%
  \AtPoint{152.385}{191.940}{\footnotesize $T$}%
  \AtPoint{110.128}{186.477}{\small (a)}%
  \AtPoint{465.938}{273.000}{\footnotesize $a_1$}%
  \AtPoint{367.742}{185.742}{\footnotesize $a_2$}%
  \AtPoint{417.382}{303.242}{\footnotesize $tv$\hspace{.582em}(leaves the box)}%
  \AtPoint{413.542}{285.061}{\footnotesize $tv^+$}%
  \AtPoint{351.839}{241.073}{\footnotesize $tv^-$}%
  \AtPoint{400.118}{252.952}{\footnotesize \color{rust}a chord with direction $v$}%
  \AtPoint{363.586}{281.704}{\footnotesize $0$}%
  \AtPoint{398.872}{216.902}{\footnotesize corners $a\ge0$}%
  \AtPoint{336.579}{186.477}{\small (b)}%
}

\expandafter\def\csname artwork7\endcsname{%
  \csname paths7\endcsname%
  \AtPoint{144.999}{131.480}{\footnotesize $\sigma^{\,i\leftarrow -}$}%
  \AtPoint{152.042}{140.314}{\footnotesize \color{rust}$B_i$}%
  \AtPoint{195.774}{131.480}{\footnotesize $\sigma^{\,i\leftarrow 0}$}%
  \AtPoint{201.648}{140.314}{\footnotesize \color{rust}$B_i$}%
  \AtPoint{244.212}{131.480}{\footnotesize $\sigma^{\,i\leftarrow +}$}%
  \AtPoint{251.255}{140.314}{\footnotesize \color{rust}$B_i$}%
  \AtPoint{141.731}{163.815}{\footnotesize the three $B_i$ add up to at least $0$,}%
  \AtPoint{139.126}{175.213}{\footnotesize and to $1/p_i$ on the line through $\zeroword$}%
  \AtPoint{126.061}{94.131}{\footnotesize an $i$-line: the same $A_i$ and the same $D_i g$}%
  \AtPoint{174.342}{105.528}{\footnotesize in all three cells}%
  \AtPoint{109.975}{83.703}{\small (a)}%
  \AtPoint{377.661}{165.051}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{377.661}{138.122}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{377.661}{111.193}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{404.590}{165.051}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{404.590}{138.122}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{404.590}{111.193}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{431.519}{165.051}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{431.519}{138.122}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{431.519}{111.193}{\footnotesize \FigureGray{0.38432}$g$}%
  \AtPoint{466.011}{165.984}{\footnotesize $D_i g$}%
  \AtPoint{466.011}{139.055}{\footnotesize $D_i g$}%
  \AtPoint{466.011}{112.125}{\footnotesize $D_i g$}%
  \AtPoint{372.611}{198.060}{\footnotesize $D_j g$}%
  \AtPoint{399.540}{198.060}{\footnotesize $D_j g$}%
  \AtPoint{426.469}{198.060}{\footnotesize $D_j g$}%
  \AtPoint{468.465}{198.761}{\footnotesize $\sum g$}%
  \AtPoint{376.370}{92.194}{\footnotesize $-$}%
  \AtPoint{404.801}{92.822}{\footnotesize $0$}%
  \AtPoint{430.228}{92.194}{\footnotesize $+$}%
  \AtPoint{355.327}{166.459}{\footnotesize $-$}%
  \AtPoint{358.331}{140.184}{\footnotesize $0$}%
  \AtPoint{355.327}{112.601}{\footnotesize $+$}%
  \AtPoint{384.316}{80.251}{\footnotesize the letter $\sigma_i$}%
  \AtPoint{341.093}{160.042}{\footnotesize \rotatebox[origin=Bl]{90}{the letter $\sigma_j$}}%
  \AtPoint{318.057}{78.034}{\small (b)}%
}

\expandafter\def\csname artwork8\endcsname{%
  \csname paths8\endcsname%
  \AtPoint{143.736}{452.398}{\footnotesize $\alpha$}%
  \AtPoint{192.897}{455.074}{\footnotesize $x(t)$}%
  \AtPoint{346.018}{454.263}{\footnotesize $T$}%
  \AtPoint{175.434}{439.727}{\footnotesize $t\,\Phi$}%
  \AtPoint{252.302}{426.991}{\footnotesize \color{bluecurve}$\varphi$}%
  \AtPoint{151.553}{478.545}{\footnotesize $(\alpha+\beta)/2$}%
  \AtPoint{346.018}{477.734}{\footnotesize $T$}%
  \AtPoint{242.789}{459.823}{\footnotesize \color{rust}$w(t)$, the midpoint}%
  \AtPoint{379.658}{469.112}{\footnotesize \color{ink}$\chi$ lives here}%
  \AtPoint{193.310}{515.671}{\footnotesize $\beta$}%
  \AtPoint{267.909}{516.303}{\footnotesize $y(t)$}%
  \AtPoint{346.018}{515.491}{\footnotesize $T$}%
  \AtPoint{249.439}{502.180}{\footnotesize $t\,\Psi$}%
  \AtPoint{321.135}{491.601}{\footnotesize \color{rust}$\psi$}%
  \AtPoint{379.658}{431.676}{\footnotesize the same fraction $t$ of}%
  \AtPoint{379.658}{443.073}{\footnotesize each mass is shaded}%
}

\expandafter\def\csname paths1\endcsname{\pdfliteral page{%
q 1 0 0 1 207.003 174.063 cm q 0 G 0 g 0.3985 w q q q 0.96078 0.93726 0.88628 rg 0.96078
0.93726 0.88628 RG 0.0 0.0 m 41.10493 19.16747 m 34.75334 32.78857 11.20146 35.24893
-11.50044 24.66289 c -34.20236 14.07686 -47.45654 -5.54636 -41.10493 -19.16747 c -34.75334
-32.78857 -11.20146 -35.24893 11.50044 -24.66289 c 34.20236 -14.07686 47.45654 5.54636
41.10493 19.16747 c h 0.0 0.0 m f 0 g 0 G Q q 0.74902 0.87059 0.85883 rg 0.74902 0.87059
0.85883 RG /pgf@CA.8 gs /pgf@ca.8 gs -12.4727 -40.36595 m -12.4727 -40.36595 m -12.4727
39.00537 l 7.93727 39.00537 l 7.93727 -40.36595 l h 7.93727 39.00537 m f 0 g 0 G Q q 0.1098
0.46275 0.44707 rg 0.1098 0.46275 0.44707 RG 0.79701 w -12.4727 -40.36595 m -12.4727
39.00537 l 7.93727 -40.36595 m 7.93727 39.00537 l S 0 g 0 G Q q 0.2 0.2 0.2 rg 0.2 0.2 0.2
RG 0.79701 w 0.0 0.0 m 41.10493 19.16747 m 34.75334 32.78857 11.20146 35.24893 -11.50044
24.66289 c -34.20236 14.07686 -47.45654 -5.54636 -41.10493 -19.16747 c -34.75334 -32.78857
-11.20146 -35.24893 11.50044 -24.66289 c 34.20236 -14.07686 47.45654 5.54636 41.10493
19.16747 c h 0.0 0.0 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG [
2.98883 1.99255 ] 0.0 d -42.68369 -49.43684 m -42.68369 3.40146 l 42.68369 -49.43684 m
42.68369 26.079 l S 0 g 0 G Q -9.40878 -35.83052 m 4.87335 -35.83052 l S q -1.0 0.0 0.0 -1.0
-7.6906 -35.83052 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343
-1.34572 l h B Q Q q 1.0 0.0 0.0 1.0 3.15517 -35.83052 cm q [ ] 0.0 d 0 j 4.21463 0.0 m
0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q -39.61977 -45.80869 m 39.61977
-45.80869 l S q -1.0 0.0 0.0 -1.0 -37.90158 -45.80869 cm q [ ] 0.0 d 0 j 4.21463 0.0 m
0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q q 1.0 0.0 0.0 1.0 37.90158
-45.80869 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l
h B Q Q Q q q 0.96078 0.93726 0.88628 rg 0.96078 0.93726 0.88628 RG 188.22359 -1.13393 m
233.57864 -1.13393 m 233.57864 13.89555 213.27281 26.07903 188.22359 26.07903 c 163.17436
26.07903 142.86853 13.89555 142.86853 -1.13393 c 142.86853 -16.16342 163.17436 -28.3469
188.22359 -28.3469 c 213.27281 -28.3469 233.57864 -16.16342 233.57864 -1.13393 c h 188.22359
-1.13393 m f 0 g 0 G Q q q 0.74902 0.87059 0.85883 rg /pgf@ca.6 gs 0.1098 0.46275 0.44707 RG
159.6398 -50.15057 m 197.01103 -36.54834 l 169.08842 40.1672 l 131.71718 26.56497 l h B Q Q
q 0.74902 0.87059 0.85883 rg /pgf@ca.6 gs 0.1098 0.46275 0.44707 RG 174.61696 -37.41809 m
204.0978 -37.41809 l 204.0978 44.22112 l 174.61696 44.22112 l h B Q q q 0.74902 0.87059
0.85883 rg /pgf@ca.6 gs 0.1098 0.46275 0.44707 RG 175.97229 -35.45549 m 211.57533 -52.0574 l
246.07684 21.9316 l 210.4738 38.53351 l h B Q Q q 0.2 0.2 0.2 rg 0.2 0.2 0.2 RG 0.79701 w
188.22359 -1.13393 m 233.57864 -1.13393 m 233.57864 13.89555 213.27281 26.07903 188.22359
26.07903 c 163.17436 26.07903 142.86853 13.89555 142.86853 -1.13393 c 142.86853 -16.16342
163.17436 -28.3469 188.22359 -28.3469 c 213.27281 -28.3469 233.57864 -16.16342 233.57864
-1.13393 c h 188.22359 -1.13393 m S 0 g 0 G Q Q Q n Q 0 g 0 G Q}}

\expandafter\def\csname paths2\endcsname{\pdfliteral page{%
q 1 0 0 1 150.945 627.294 cm q 0 G 0 g 0.3985 w q q 0.0549 0.35294 0.36078 RG 0.9433 0.96118
0.96164 rg q 0.0549 0.35294 0.36078 RG 0.9433 0.96118 0.96164 rg 63.93452 34.46805 m
-63.93452 34.46805 l -65.035 34.46805 -65.92708 33.57596 -65.92708 32.4755 c -65.92708
6.07573 l -65.92708 4.97527 -65.035 4.08318 -63.93452 4.08318 c 63.93452 4.08318 l 65.035
4.08318 65.92708 4.97527 65.92708 6.07573 c 65.92708 32.4755 l 65.92708 33.57596 65.035
34.46805 63.93452 34.46805 c h -65.92708 4.08318 m B Q Q q 0.0549 0.35294 0.36078 RG 0.9433
0.96118 0.96164 rg q 0.0549 0.35294 0.36078 RG 0.9433 0.96118 0.96164 rg 63.93452 -4.08318 m
-63.93452 -4.08318 l -65.035 -4.08318 -65.92708 -4.97527 -65.92708 -6.07573 c -65.92708
-32.4755 l -65.92708 -33.57596 -65.035 -34.46805 -63.93452 -34.46805 c 63.93452 -34.46805 l
65.035 -34.46805 65.92708 -33.57596 65.92708 -32.4755 c 65.92708 -6.07573 l 65.92708
-4.97527 65.035 -4.08318 63.93452 -4.08318 c h -65.92708 -34.46805 m B Q Q q 0.0549 0.35294
0.36078 RG 0.9433 0.96118 0.96164 rg q 0.0549 0.35294 0.36078 RG 0.9433 0.96118 0.96164 rg
195.74724 19.61336 m 107.56396 19.61336 l 106.46349 19.61336 105.57141 18.72127 105.57141
17.6208 c 105.57141 -17.6208 l 105.57141 -18.72127 106.46349 -19.61336 107.56396 -19.61336 c
195.74724 -19.61336 l 196.8477 -19.61336 197.73979 -18.72127 197.73979 -17.6208 c 197.73979
17.6208 l 197.73979 18.72127 196.8477 19.61336 195.74724 19.61336 c h 105.57141 -19.61336 m
B Q Q q 0.0549 0.35294 0.36078 RG 0.9433 0.96118 0.96164 rg q 0.0549 0.35294 0.36078 RG
0.9433 0.96118 0.96164 rg 357.32417 15.46095 m 257.80193 15.46095 l 256.70145 15.46095
255.80937 14.56886 255.80937 13.4684 c 255.80937 -13.4684 l 255.80937 -14.56886 256.70145
-15.46095 257.80193 -15.46095 c 357.32417 -15.46095 l 358.42464 -15.46095 359.31673
-14.56886 359.31673 -13.4684 c 359.31673 13.4684 l 359.31673 14.56886 358.42464 15.46095
357.32417 15.46095 c h 255.80937 -15.46095 m B Q Q q 0.0549 0.35294 0.36078 RG 0.9433
0.96118 0.96164 rg q 0.0549 0.35294 0.36078 RG 0.9433 0.96118 0.96164 rg 63.93452 -42.92757
m -63.93452 -42.92757 l -65.035 -42.92757 -65.92708 -43.81966 -65.92708 -44.92012 c
-65.92708 -71.30194 l -65.92708 -72.4024 -65.035 -73.2945 -63.93452 -73.2945 c 63.93452
-73.2945 l 65.035 -73.2945 65.92708 -72.4024 65.92708 -71.30194 c 65.92708 -44.92012 l
65.92708 -43.81966 65.035 -42.92757 63.93452 -42.92757 c h -65.92708 -73.2945 m B Q Q q
0.0549 0.35294 0.36078 RG 0.9433 0.96118 0.96164 rg q 0.0549 0.35294 0.36078 RG 0.9433
0.96118 0.96164 rg 357.32417 -48.6509 m 257.80193 -48.6509 l 256.70145 -48.6509 255.80937
-49.54298 255.80937 -50.64345 c 255.80937 -65.57861 l 255.80937 -66.67908 256.70145
-67.57117 257.80193 -67.57117 c 357.32417 -67.57117 l 358.42464 -67.57117 359.31673
-66.67908 359.31673 -65.57861 c 359.31673 -50.64345 l 359.31673 -49.54298 358.42464 -48.6509
357.32417 -48.6509 c h 255.80937 -67.57117 m B Q Q q 0.79701 w 0.0549 0.35294 0.36078 rg
0.0549 0.35294 0.36078 RG 66.12633 19.27562 m 77.46487 19.27562 l 77.46487 4.53558 l
101.6653 4.53558 l S q 1.0 0.0 0.0 1.0 99.3945 4.53558 cm q [ ] 0.0 d 0 j 4.84268 0.0 m
1.28693 1.34647 l 2.47006 0.0 l 1.28693 -1.34647 l h B Q Q 0 g 0 G Q q 0.79701 w 0.0549
0.35294 0.36078 rg 0.0549 0.35294 0.36078 RG 66.12633 -19.27562 m 77.46487 -19.27562 l
77.46487 -4.53558 l 101.6653 -4.53558 l S q 1.0 0.0 0.0 1.0 99.3945 -4.53558 cm q [ ] 0.0 d
0 j 4.84268 0.0 m 1.28693 1.34647 l 2.47006 0.0 l 1.28693 -1.34647 l h B Q Q 0 g 0 G Q q
0.79701 w 0.0549 0.35294 0.36078 rg 0.0549 0.35294 0.36078 RG 197.93904 0.0 m 251.90326 0.0
l S q 1.0 0.0 0.0 1.0 249.63246 0.0 cm q [ ] 0.0 d 0 j 4.84268 0.0 m 1.28693 1.34647 l
2.47006 0.0 l 1.28693 -1.34647 l h B Q Q 0 g 0 G Q q 0.79701 w 0.0549 0.35294 0.36078 rg
0.0549 0.35294 0.36078 RG 307.56305 -15.6602 m 307.56305 -44.7448 l S q 0.0 -1.0 1.0 0.0
307.56305 -42.47398 cm q [ ] 0.0 d 0 j 4.84268 0.0 m 1.28693 1.34647 l 2.47006 0.0 l 1.28693
-1.34647 l h B Q Q 0 g 0 G Q q 0.79701 w 0.0549 0.35294 0.36078 rg 0.0549 0.35294 0.36078 RG
66.12633 -58.11102 m 251.90326 -58.11102 l S q 1.0 0.0 0.0 1.0 249.63246 -58.11102 cm q [ ]
0.0 d 0 j 4.84268 0.0 m 1.28693 1.34647 l 2.47006 0.0 l 1.28693 -1.34647 l h B Q Q 0 g 0 G Q
Q n Q 0 g 0 G Q}}

\expandafter\def\csname paths3\endcsname{\pdfliteral page{%
q 1 0 0 1 187.407 713.127 cm q 0 G 0 g 0.3985 w q q q 0.96078 0.93726 0.88628 rg 0.96078
0.93726 0.88628 RG 0.0 0.0 m 53.85875 0.0 m 53.85875 17.84738 29.74573 32.31516 0.0 32.31516
c -29.74573 32.31516 -53.85875 17.84738 -53.85875 0.0 c -53.85875 -17.84738 -29.74573
-32.31516 0.0 -32.31516 c 29.74573 -32.31516 53.85875 -17.84738 53.85875 0.0 c h 0.0 0.0 m f
0 g 0 G Q q 0.74902 0.87059 0.85883 rg 0.74902 0.87059 0.85883 RG /pgf@CA.8 gs /pgf@ca.8 gs
-61.93764 -19.38918 m -61.93764 -19.38918 m -61.93764 -3.23137 l 61.93764 -3.23137 l
61.93764 -19.38918 l h 61.93764 -3.23137 m f 0 g 0 G Q q 0.1098 0.46275 0.44707 rg 0.1098
0.46275 0.44707 RG 0.79701 w -61.93764 -19.38918 m 61.93764 -19.38918 l -61.93764 -3.23137 m
61.93764 -3.23137 l S 0 g 0 G Q q 0.2 0.2 0.2 rg 0.2 0.2 0.2 RG 0.79701 w 0.0 0.0 m 53.85875
0.0 m 53.85875 17.84738 29.74573 32.31516 0.0 32.31516 c -29.74573 32.31516 -53.85875
17.84738 -53.85875 0.0 c -53.85875 -17.84738 -29.74573 -32.31516 0.0 -32.31516 c 29.74573
-32.31516 53.85875 -17.84738 53.85875 0.0 c h 0.0 0.0 m S 0 g 0 G Q q 0.54903 0.54903
0.54903 rg 0.54903 0.54903 0.54903 RG [ 0.3985 0.99628 ] 0.0 d -74.05579 -32.31516 m 0.0
-32.31516 l -74.05579 32.31516 m 0.0 32.31516 l S 0 g 0 G Q -74.05579 -39.04749 m -74.05579
42.71593 l S q 0.0 1.0 -1.0 0.0 -74.05579 40.99774 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343
1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q -75.94104 -32.31516 m -72.17053 -32.31516
l S -75.94104 -19.38918 m -72.17053 -19.38918 l S -75.94104 -3.23137 m -72.17053 -3.23137 l
S -75.94104 32.31516 m -72.17053 32.31516 l S 67.32343 -32.046 m 67.32343 -32.046 m 68.2201
-31.5977 68.81784 -30.55159 68.81784 -29.05717 c 68.81784 -28.97577 l 68.81784 -27.48135
69.4156 -26.43524 70.31226 -25.98694 c 69.4156 -25.53864 68.81784 -24.49252 68.81784
-22.99811 c 68.81784 -22.9167 l 68.81784 -21.42229 68.2201 -20.37617 67.32343 -19.92787 c S
67.32343 -18.85046 m 67.32343 -18.85046 m 68.2201 -18.40216 68.81784 -17.35605 68.81784
-15.86163 c 68.81784 -14.29909 l 68.81784 -12.80467 69.4156 -11.75858 70.31226 -11.31026 c
69.4156 -10.86195 68.81784 -9.81584 68.81784 -8.32143 c 68.81784 -6.7589 l 68.81784 -5.26448
68.2201 -4.21837 67.32343 -3.77007 c S 67.32343 -2.69308 m 67.32343 -2.69308 m 68.2201
-2.24478 68.81784 -1.19867 68.81784 0.29573 c 68.81784 11.68762 l 68.81784 13.18204 69.4156
14.22815 70.31226 14.67645 c 69.4156 15.12476 68.81784 16.17087 68.81784 17.66528 c 68.81784
29.05717 l 68.81784 30.55159 68.2201 31.5977 67.32343 32.046 c S 94.25282 -32.046 m 94.25282
-32.046 m 95.44836 -31.44826 96.24538 -30.05345 96.24538 -28.0609 c 96.24538 -3.9851 l
96.24538 -1.99255 97.04239 -0.59773 98.23793 0.0 c 97.04239 0.59773 96.24538 1.99255
96.24538 3.9851 c 96.24538 28.0609 l 96.24538 30.05345 95.44836 31.44826 94.25282 32.046 c S
25.58281 16.69604 m 27.09714 16.69604 m 27.09714 17.53241 26.41916 18.21039 25.58281
18.21039 c 24.74646 18.21039 24.06848 17.53241 24.06848 16.69604 c 24.06848 15.8597 24.74646
15.18172 25.58281 15.18172 c 26.41916 15.18172 27.09714 15.8597 27.09714 16.69604 c h
25.58281 16.69604 m f q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 0.79701 w
25.58281 1.41725 m 25.58281 11.50871 l S q 0.0 -1.0 1.0 0.0 25.58281 3.88234 cm q [ ] 0.0 d
0 j 5.44046 0.0 m 1.28699 1.5706 l 2.66432 0.0 l 1.28699 -1.5706 l h B Q Q q 0.0 1.0 -1.0
0.0 25.58281 9.04364 cm q [ ] 0.0 d 0 j 5.44046 0.0 m 1.28699 1.5706 l 2.66432 0.0 l 1.28699
-1.5706 l h B Q Q 0 g 0 G Q Q q q 0.74902 0.87059 0.85883 rg 0.74902 0.87059 0.85883 RG
/pgf@CA.7 gs /pgf@ca.7 gs 208.34921 -36.28354 m 208.34921 -36.28354 m 208.34921 41.52779 l
237.5464 41.52779 l 237.5464 -36.28354 l h 237.5464 41.52779 m f 0 g 0 G Q 171.85275 7.08669
m 316.23466 7.08669 l S q 1.0 0.0 0.0 1.0 314.51648 7.08669 cm q [ ] 0.0 d 0 j 4.21463 0.0 m
0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q q 0.54903 0.54903 0.54903 rg
0.54903 0.54903 0.54903 RG [ 0.3985 0.99628 ] 0.0 d 184.9914 -36.28354 m 184.9914 41.52779 l
301.78009 -36.28354 m 301.78009 41.52779 l S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903
0.54903 0.54903 RG 0.79701 w 184.9914 19.84267 m 301.78009 19.84267 l S 0 g 0 G Q q 0.17647
0.37256 0.63922 rg 0.17647 0.37256 0.63922 RG 1.19553 w 184.9914 17.2915 m 301.78009
-33.73239 l S 0 g 0 G Q q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 1.19553 w
184.9914 -15.8741 m 301.78009 35.1498 l S 0 g 0 G Q q 0.17647 0.37256 0.63922 rg 0.17647
0.37256 0.63922 RG 184.9914 17.2915 m 186.7847 17.2915 m 186.7847 18.28192 185.98181 19.0848
184.9914 19.0848 c 184.00096 19.0848 183.19809 18.28192 183.19809 17.2915 c 183.19809
16.30107 184.00096 15.4982 184.9914 15.4982 c 185.98181 15.4982 186.7847 16.30107 186.7847
17.2915 c h 184.9914 17.2915 m f 0 g 0 G Q q 0.76863 0.30588 0.16864 rg 0.76863 0.30588
0.16864 RG 301.78009 35.1498 m 303.5734 35.1498 m 303.5734 36.14021 302.77051 36.9431
301.78009 36.9431 c 300.78967 36.9431 299.98679 36.14021 299.98679 35.1498 c 299.98679
34.15936 300.78967 33.35649 301.78009 33.35649 c 302.77051 33.35649 303.5734 34.15936
303.5734 35.1498 c h 301.78009 35.1498 m f 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903
0.54903 0.54903 RG 188.05531 -54.77988 m 298.71617 -54.77988 l S q -1.0 0.0 0.0 -1.0
189.7735 -54.77988 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343
-1.34572 l h B Q Q q 1.0 0.0 0.0 1.0 296.99799 -54.77988 cm q [ ] 0.0 d 0 j 4.21463 0.0 m
0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 0 g 0 G Q Q Q n Q 0 g 0 G Q}}

\expandafter\def\csname paths4\endcsname{\pdfliteral page{%
q 1 0 0 1 122.573 608.475 cm q 0 G 0 g 0.3985 w q q 0.97687 0.93059 0.91687 rg 0.97687
0.93059 0.91687 RG 65.19774 55.27618 m 65.19774 55.27618 m 65.19774 110.55237 l 130.39548
110.55237 l 130.39548 55.27618 l h 130.39548 110.55237 m f 0 g 0 G Q q 0.92589 0.94353
0.96753 rg 0.92589 0.94353 0.96753 RG 0.0 0.0 m 0.0 0.0 m 0.0 55.27618 l 65.19774 55.27618 l
65.19774 0.0 l h 65.19774 55.27618 m f 0 g 0 G Q q 0.92589 0.94353 0.96753 rg 0.92589
0.94353 0.96753 RG 130.39548 0.0 m 130.39548 0.0 m 130.39548 55.27618 l 195.59322 55.27618 l
195.59322 0.0 l h 195.59322 55.27618 m f 0 g 0 G Q q 0.92589 0.94353 0.96753 rg 0.92589
0.94353 0.96753 RG 0.0 110.55237 m 0.0 110.55237 m 0.0 165.82855 l 65.19774 165.82855 l
65.19774 110.55237 l h 65.19774 165.82855 m f 0 g 0 G Q q 0.92589 0.94353 0.96753 rg 0.92589
0.94353 0.96753 RG 130.39548 110.55237 m 130.39548 110.55237 m 130.39548 165.82855 l
195.59322 165.82855 l 195.59322 110.55237 l h 195.59322 165.82855 m f 0 g 0 G Q q 0.54903
0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 0.0 0.0 m 0.0 0.0 m 0.0 55.27618 l 65.19774
55.27618 l 65.19774 0.0 l h 65.19774 55.27618 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg
0.54903 0.54903 0.54903 RG 0.0 55.27618 m 0.0 55.27618 m 0.0 110.55237 l 65.19774 110.55237
l 65.19774 55.27618 l h 65.19774 110.55237 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg
0.54903 0.54903 0.54903 RG 0.0 110.55237 m 0.0 110.55237 m 0.0 165.82855 l 65.19774
165.82855 l 65.19774 110.55237 l h 65.19774 165.82855 m S 0 g 0 G Q q 0.54903 0.54903
0.54903 rg 0.54903 0.54903 0.54903 RG 65.19774 0.0 m 65.19774 0.0 m 65.19774 55.27618 l
130.39548 55.27618 l 130.39548 0.0 l h 130.39548 55.27618 m S 0 g 0 G Q q 0.54903 0.54903
0.54903 rg 0.54903 0.54903 0.54903 RG 65.19774 55.27618 m 65.19774 55.27618 m 65.19774
110.55237 l 130.39548 110.55237 l 130.39548 55.27618 l h 130.39548 110.55237 m S 0 g 0 G Q q
0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 65.19774 110.55237 m 65.19774
110.55237 m 65.19774 165.82855 l 130.39548 165.82855 l 130.39548 110.55237 l h 130.39548
165.82855 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 130.39548
0.0 m 130.39548 0.0 m 130.39548 55.27618 l 195.59322 55.27618 l 195.59322 0.0 l h 195.59322
55.27618 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 130.39548
55.27618 m 130.39548 55.27618 m 130.39548 110.55237 l 195.59322 110.55237 l 195.59322
55.27618 l h 195.59322 110.55237 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903
0.54903 RG 130.39548 110.55237 m 130.39548 110.55237 m 130.39548 165.82855 l 195.59322
165.82855 l 195.59322 110.55237 l h 195.59322 165.82855 m S 0 g 0 G Q q 0.17647 0.37256
0.63922 rg 0.17647 0.37256 0.63922 RG 0.79701 w 0.0 0.0 m 0.0 0.0 m 0.0 55.27618 l 65.19774
55.27618 l 65.19774 0.0 l h 65.19774 55.27618 m S 0 g 0 G Q q 0.17647 0.37256 0.63922 rg
0.17647 0.37256 0.63922 RG 0.79701 w 130.39548 0.0 m 130.39548 0.0 m 130.39548 55.27618 l
195.59322 55.27618 l 195.59322 0.0 l h 195.59322 55.27618 m S 0 g 0 G Q q 0.17647 0.37256
0.63922 rg 0.17647 0.37256 0.63922 RG 0.79701 w 0.0 110.55237 m 0.0 110.55237 m 0.0
165.82855 l 65.19774 165.82855 l 65.19774 110.55237 l h 65.19774 165.82855 m S 0 g 0 G Q q
0.17647 0.37256 0.63922 rg 0.17647 0.37256 0.63922 RG 0.79701 w 130.39548 110.55237 m
130.39548 110.55237 m 130.39548 165.82855 l 195.59322 165.82855 l 195.59322 110.55237 l h
195.59322 165.82855 m S 0 g 0 G Q q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG
0.79701 w 65.19774 55.27618 m 65.19774 55.27618 m 65.19774 110.55237 l 130.39548 110.55237 l
130.39548 55.27618 l h 130.39548 110.55237 m S 0 g 0 G Q q q 0.71648 0.80588 0.80823 rg
0.0549 0.35294 0.36078 RG 21.2601 8.50412 m 21.2601 8.50412 m 21.2601 31.18164 l 43.93762
31.18164 l 43.93762 8.50412 l h 43.93762 31.18164 m B Q Q q q 0.71648 0.80588 0.80823 rg
0.0549 0.35294 0.36078 RG 151.6556 8.50412 m 151.6556 8.50412 m 151.6556 31.18164 l
174.33311 31.18164 l 174.33311 8.50412 l h 174.33311 31.18164 m B Q Q q q 0.71648 0.80588
0.80823 rg 0.0549 0.35294 0.36078 RG 21.2601 119.0565 m 21.2601 119.0565 m 21.2601 141.73402
l 43.93762 141.73402 l 43.93762 119.0565 l h 43.93762 141.73402 m B Q Q q q 0.71648 0.80588
0.80823 rg 0.0549 0.35294 0.36078 RG 151.6556 119.0565 m 151.6556 119.0565 m 151.6556
141.73402 l 174.33311 141.73402 l 174.33311 119.0565 l h 174.33311 141.73402 m B Q Q q q
21.2601 62.36288 m 21.2601 62.36288 m 21.2601 94.96153 l 43.93762 94.96153 l 43.93762
62.36288 l h 43.93762 94.96153 m W n 1 0 0 1 32.59885 78.6622 cm 1.0 0.0 0.0 1.0 0.0 0.0 cm
0.4536 0 0 0.65204 0.0 0.0 cm q q 1 0 0 1 -50 -50 cm 0 0 100 100 re W n /PlankShade1 sh Q Q
Q q 0.0549 0.35294 0.36078 rg 0.0549 0.35294 0.36078 RG 21.2601 94.96153 m 21.2601 62.36288
l 43.93762 62.36288 l 43.93762 94.96153 l S 0 g 0 G Q Q q q 151.6556 62.36288 m 151.6556
62.36288 m 151.6556 94.96153 l 174.33311 94.96153 l 174.33311 62.36288 l h 174.33311
94.96153 m W n 1 0 0 1 162.99435 78.6622 cm 1.0 0.0 0.0 1.0 0.0 0.0 cm 0.4536 0 0 0.65204
0.0 0.0 cm q q 1 0 0 1 -50 -50 cm 0 0 100 100 re W n /PlankShade1 sh Q Q Q q 0.0549 0.35294
0.36078 rg 0.0549 0.35294 0.36078 RG 151.6556 94.96153 m 151.6556 62.36288 l 174.33311
62.36288 l 174.33311 94.96153 l S 0 g 0 G Q Q q q 79.37114 8.50412 m 79.37114 8.50412 m
79.37114 31.18164 l 116.22206 31.18164 l 116.22206 8.50412 l h 116.22206 31.18164 m W n 1 0
0 1 97.7966 19.84286 cm 0.0 1.0 -1.0 0.0 0.0 0.0 cm 0.4536 0 0 0.7371 0.0 0.0 cm q q 1 0 0 1
-50 -50 cm 0 0 100 100 re W n /PlankShade2 sh Q Q Q q 0.0549 0.35294 0.36078 rg 0.0549
0.35294 0.36078 RG 116.22206 8.50412 m 79.37114 8.50412 l 79.37114 31.18164 l 116.22206
31.18164 l S 0 g 0 G Q Q q q 79.37114 119.0565 m 79.37114 119.0565 m 79.37114 141.73402 l
116.22206 141.73402 l 116.22206 119.0565 l h 116.22206 141.73402 m W n 1 0 0 1 97.7966
130.39526 cm 0.0 1.0 -1.0 0.0 0.0 0.0 cm 0.4536 0 0 0.7371 0.0 0.0 cm q q 1 0 0 1 -50 -50 cm
0 0 100 100 re W n /PlankShade2 sh Q Q Q q 0.0549 0.35294 0.36078 rg 0.0549 0.35294 0.36078
RG 116.22206 119.0565 m 79.37114 119.0565 l 79.37114 141.73402 l 116.22206 141.73402 l S 0 g
0 G Q Q q q 79.37114 62.36288 m 79.37114 62.36288 m 79.37114 94.96153 l 116.22206 94.96153 l
116.22206 62.36288 l h 116.22206 94.96153 m W n 1 0 0 1 97.7966 78.6622 cm 1.0 0.0 0.0 1.0
0.0 0.0 cm 0.7371 0 0 0.65204 0.0 0.0 cm q q 1 0 0 1 -50 -50 cm 0 0 100 100 re W n
/PlankShade3 sh Q Q Q q 0.0549 0.35294 0.36078 rg 0.0549 0.35294 0.36078 RG 116.22206
62.36288 m 79.37114 62.36288 l 79.37114 94.96153 l S 0 g 0 G Q Q q q 0.97687 0.93059 0.91687
rg 0.76863 0.30588 0.16864 RG 0.79701 w 212.03444 152.50552 m 212.03444 152.50552 m
212.03444 162.14334 l 221.67224 162.14334 l 221.67224 152.50552 l h 221.67224 162.14334 m B
Q q 0.92589 0.94353 0.96753 rg 0.17647 0.37256 0.63922 RG 0.79701 w 212.03444 134.07985 m
212.03444 134.07985 m 212.03444 143.7181 l 221.67224 143.7181 l 221.67224 134.07985 l h
221.67224 143.7181 m B Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 212.03444
115.65459 m 212.03444 115.65459 m 212.03444 125.2924 l 221.67224 125.2924 l 221.67224
115.65459 l h 221.67224 125.2924 m S 0 g 0 G Q q q 0.71648 0.80588 0.80823 rg 0.0549 0.35294
0.36078 RG 212.03444 65.19731 m 212.03444 65.19731 m 212.03444 78.80394 l 225.64107 78.80394
l 225.64107 65.19731 l h 225.64107 78.80394 m B Q Q q q 212.03444 38.26791 m 212.03444
38.26791 m 212.03444 51.87456 l 234.14522 51.87456 l 234.14522 38.26791 l h 234.14522
51.87456 m W n 1 0 0 1 223.08981 45.07123 cm 0.0 1.0 -1.0 0.0 0.0 0.0 cm 0.27216 0 0 0.44226
0.0 0.0 cm q q 1 0 0 1 -50 -50 cm 0 0 100 100 re W n /PlankShade2 sh Q Q Q q 0.0549 0.35294
0.36078 rg 0.0549 0.35294 0.36078 RG 234.14522 38.26791 m 212.03444 38.26791 l 212.03444
51.87456 l 234.14522 51.87456 l S 0 g 0 G Q Q Q Q n Q 0 g 0 G Q}}

\expandafter\def\csname paths5\endcsname{\pdfliteral page{%
q 1 0 0 1 160.477 709.391 cm q 0 G 0 g 0.3985 w q q q 0.96992 0.90976 0.89192 rg 0.96992
0.90976 0.89192 RG 0.0 0.0 m 0.0 0.0 m 0.0 44.6459 l 44.6459 44.6459 l 44.6459 0.0 l h
44.6459 44.6459 m f 0 g 0 G Q -58.67757 0.0 m 47.95999 0.0 l S q 1.0 0.0 0.0 1.0 46.24179
0.0 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q
Q 0.0 -48.47253 m 0.0 47.95999 l S q 0.0 1.0 -1.0 0.0 0.0 46.24179 cm q [ ] 0.0 d 0 j
4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q q 0.0549 0.35294
0.36078 rg 0.0549 0.35294 0.36078 RG 0.79701 w -56.12622 28.06328 m 48.47253 -24.23627 l S 0
g 0 G Q q 0.74902 0.87059 0.85883 rg 0.1098 0.46275 0.44707 RG 0.79701 w -8.54665 -17.11864
m 17.69301 -30.23848 m 20.84344 -23.9376 11.64958 -12.956 -2.84235 -5.71002 c -17.3343
1.53593 -31.6359 2.30206 -34.78633 -3.9988 c -37.93675 -10.29967 -28.7429 -21.28127
-14.25095 -28.52725 c 0.24098 -35.77322 14.54259 -36.53935 17.69301 -30.23848 c h -8.54665
-17.11864 m B Q q 1.19553 w 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 0.0 0.0 m
11.72551 23.45119 l S q 0.4472 0.89438 -0.89438 0.4472 10.28912 20.5785 cm q [ ] 0.0 d 0 j
6.66628 0.0 m 1.93044 1.79556 l 3.5108 0.0 l 1.93044 -1.79556 l h B Q Q 0 g 0 G Q Q q q
0.9433 0.96118 0.96164 rg 0.9433 0.96118 0.96164 RG 181.4194 -45.35506 m 181.4194 -45.35506
m 181.4194 39.68625 l 266.46071 39.68625 l 266.46071 -45.35506 l h 266.46071 39.68625 m f 0
g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 181.4194 -45.35506 m
181.4194 -45.35506 m 181.4194 39.68625 l 266.46071 39.68625 l 266.46071 -45.35506 l h
266.46071 39.68625 m S 0 g 0 G Q q 0.74902 0.87059 0.85883 rg 0.1098 0.46275 0.44707 RG
181.4194 -45.35506 m 181.4194 -45.35506 m 181.4194 -28.34679 l 198.42766 -28.34679 l
198.42766 -45.35506 l h 198.42766 -28.34679 m B Q q 0.74902 0.87059 0.85883 rg 0.1098
0.46275 0.44707 RG 198.42766 -35.15 m 198.42766 -35.15 m 198.42766 -18.14172 l 215.43593
-18.14172 l 215.43593 -35.15 l h 215.43593 -18.14172 m B Q q 0.74902 0.87059 0.85883 rg
0.1098 0.46275 0.44707 RG 215.43593 -24.94493 m 215.43593 -24.94493 m 215.43593 -7.93668 l
232.44418 -7.93668 l 232.44418 -24.94493 l h 232.44418 -7.93668 m B Q q 0.74902 0.87059
0.85883 rg 0.1098 0.46275 0.44707 RG 232.44418 -14.73988 m 232.44418 -14.73988 m 232.44418
2.26837 l 249.45245 2.26837 l 249.45245 -14.73988 l h 249.45245 2.26837 m B Q q 0.74902
0.87059 0.85883 rg 0.1098 0.46275 0.44707 RG 249.45245 -4.53482 m 249.45245 -4.53482 m
249.45245 12.47343 l 266.46071 12.47343 l 266.46071 -4.53482 l h 266.46071 12.47343 m B Q
181.4194 -45.35506 m 278.70413 -45.35506 l S q 1.0 0.0 0.0 1.0 276.98593 -45.35506 cm q [ ]
0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 181.4194
-45.35506 m 181.4194 48.52805 l S q 0.0 1.0 -1.0 0.0 181.4194 46.80986 cm q [ ] 0.0 d 0 j
4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q q 0.76863 0.30588
0.16864 rg 0.76863 0.30588 0.16864 RG 1.19553 w 181.4194 -45.35506 m 274.79515 10.67026 l S
q 0.85747 0.5145 -0.5145 0.85747 272.04102 9.01773 cm q [ ] 0.0 d 0 j 6.66628 0.0 m 1.93044
1.79556 l 3.5108 0.0 l 1.93044 -1.79556 l h B Q Q 0 g 0 G Q Q Q n Q 0 g 0 G Q}}

\expandafter\def\csname paths6\endcsname{\pdfliteral page{%
q 1 0 0 1 162.254 548.205 cm q 0 G 0 g 0.3985 w q q q 0.96992 0.90976 0.89192 rg 0.96992
0.90976 0.89192 RG 0.0 0.0 m 0.0 0.0 m 0.0 104.82663 l 104.82663 104.82663 l 104.82663 0.0 l
h 104.82663 104.82663 m f 0 g 0 G Q q 0.92596 0.77788 0.73396 rg 0.92596 0.77788 0.73396 RG
0.0 0.0 m 0.0 0.0 m 0.0 23.15927 l 30.47281 23.15927 l 30.47281 0.0 l h 30.47281 23.15927 m
f 0 g 0 G Q q 0.79208 0.85765 0.85938 rg 0.79208 0.85765 0.85938 RG 30.47281 23.15927 m
30.47281 23.15927 m 30.47281 104.82663 l 104.82663 104.82663 l 104.82663 23.15927 l h
104.82663 104.82663 m f 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG
30.47281 0.0 m 30.47281 104.82663 l 0.0 23.15927 m 104.82663 23.15927 l S 0 g 0 G Q 0.0 0.0
m 0.0 0.0 m 0.0 104.82663 l 104.82663 104.82663 l 104.82663 0.0 l h 104.82663 104.82663 m S
q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 1.59404 w 0.0 0.0 m 0.0 104.82663 l
S 0 g 0 G Q q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 1.59404 w 0.0 0.0 m
104.82663 0.0 l S 0 g 0 G Q 0.0 0.0 m 1.7136 0.0 m 1.7136 0.9464 0.9464 1.7136 0.0 1.7136 c
-0.9464 1.7136 -1.7136 0.9464 -1.7136 0.0 c -1.7136 -0.9464 -0.9464 -1.7136 0.0 -1.7136 c
0.9464 -1.7136 1.7136 -0.9464 1.7136 0.0 c h 0.0 0.0 m f 30.47281 23.15927 m 32.01505
23.15927 m 32.01505 24.01102 31.32457 24.70149 30.47281 24.70149 c 29.62106 24.70149
28.93059 24.01102 28.93059 23.15927 c 28.93059 22.30751 29.62106 21.61703 30.47281 21.61703
c 31.32457 21.61703 32.01505 22.30751 32.01505 23.15927 c h 30.47281 23.15927 m f q 0.3985 w
12.82635 9.42027 m -18.28369 -18.28369 l S q 0.74677 0.66501 -0.66501 0.74677 11.54327
8.27766 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h
B Q Q Q 0.0 107.26424 m 0.0 107.26424 m 0.4483 108.1609 1.49442 108.75865 2.98883 108.75865
c 12.24757 108.75865 l 13.74199 108.75865 14.7881 109.35641 15.2364 110.25307 c 15.68471
109.35641 16.73082 108.75865 18.22523 108.75865 c 27.48398 108.75865 l 28.9784 108.75865
30.0245 108.1609 30.47281 107.26424 c S 107.26424 0.0 m 107.26424 0.0 m 108.1609 0.4483
108.75865 1.49442 108.75865 2.98883 c 108.75865 8.5908 l 108.75865 10.08522 109.35641
11.13132 110.25307 11.57964 c 109.35641 12.02794 108.75865 13.07405 108.75865 14.56847 c
108.75865 20.17044 l 108.75865 21.66486 108.1609 22.71095 107.26424 23.15927 c S Q q q
0.90549 0.93529 0.93608 rg 0.90549 0.93529 0.93608 RG 209.65327 21.94028 m 209.65327
21.94028 m 209.65327 95.07509 l 292.53925 95.07509 l 292.53925 21.94028 l h 292.53925
95.07509 m f 0 g 0 G Q 209.65327 21.94028 m 296.78888 21.94028 l S q 1.0 0.0 0.0 1.0
295.0707 21.94028 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343
-1.34572 l h B Q Q 209.65327 21.94028 m 209.65327 99.32474 l S q 0.0 1.0 -1.0 0.0 209.65327
97.60654 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l
h B Q Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 0.79701 w [ 2.98883 1.99255
] 0.0 d 209.65327 21.94028 m 247.73834 -4.94336 l S q 0.81694 -0.57664 0.57664 0.81694
245.72453 -3.52188 cm q [ ] 0.0 d 0 j 5.44046 0.0 m 1.28699 1.5706 l 2.66432 0.0 l 1.28699
-1.5706 l h B Q Q 0 g 0 G Q 258.40982 21.94028 m 259.95204 21.94028 m 259.95204 22.79202
259.26157 23.4825 258.40982 23.4825 c 257.55806 23.4825 256.8676 22.79202 256.8676 21.94028
c 256.8676 21.08853 257.55806 20.39806 258.40982 20.39806 c 259.26157 20.39806 259.95204
21.08853 259.95204 21.94028 c h 258.40982 21.94028 m f 209.65327 56.31374 m 211.1955
56.31374 m 211.1955 57.16548 210.50502 57.85596 209.65327 57.85596 c 208.80153 57.85596
208.11105 57.16548 208.11105 56.31374 c 208.11105 55.46198 208.80153 54.7715 209.65327
54.7715 c 210.50502 54.7715 211.1955 55.46198 211.1955 56.31374 c h 209.65327 56.31374 m f q
0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 1.19553 w 209.65327 56.31374 m 252.488
26.12956 l S q 0.8174 -0.576 0.576 0.8174 249.86258 27.97964 cm q [ ] 0.0 d 0 j 6.66628 0.0
m 1.93044 1.79556 l 3.5108 0.0 l 1.93044 -1.79556 l h B Q Q 0 g 0 G Q 209.65327 21.94028 m
211.36687 21.94028 m 211.36687 22.88667 210.59967 23.65387 209.65327 23.65387 c 208.70688
23.65387 207.93968 22.88667 207.93968 21.94028 c 207.93968 20.99388 208.70688 20.22668
209.65327 20.22668 c 210.59967 20.22668 211.36687 20.99388 211.36687 21.94028 c h 209.65327
21.94028 m f Q Q n Q 0 g 0 G Q}}

\expandafter\def\csname paths7\endcsname{\pdfliteral page{%
q 1 0 0 1 131.373 696.901 cm q 0 G 0 g 0.3985 w q q q 0.54903 0.54903 0.54903 rg 0.54903
0.54903 0.54903 RG 0.0 0.0 m 0.0 0.0 m 0.0 26.92937 l 49.6069 26.92937 l 49.6069 0.0 l h
49.6069 26.92937 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG
49.6069 0.0 m 49.6069 0.0 m 49.6069 26.92937 l 99.21382 26.92937 l 99.21382 0.0 l h 99.21382
26.92937 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 99.21382 0.0
m 99.21382 0.0 m 99.21382 26.92937 l 148.82074 26.92937 l 148.82074 0.0 l h 148.82074
26.92937 m S 0 g 0 G Q 1.4174 -3.40146 m 1.4174 -3.40146 m 2.01515 -4.59702 3.40996 -5.39401
5.40251 -5.39401 c 70.42526 -5.39401 l 72.41782 -5.39401 73.81262 -6.19102 74.41037 -7.38657
c 75.0081 -6.19102 76.40292 -5.39401 78.39548 -5.39401 c 143.41821 -5.39401 l 145.41077
-5.39401 146.80557 -4.59702 147.40332 -3.40146 c S 1.4174 30.33128 m 1.4174 30.33128 m
2.01515 31.52682 3.40996 32.32384 5.40251 32.32384 c 70.42526 32.32384 l 72.41782 32.32384
73.81262 33.12085 74.41037 34.31639 c 75.0081 33.12085 76.40292 32.32384 78.39548 32.32384 c
143.41821 32.32384 l 145.41077 32.32384 146.80557 31.52682 147.40332 30.33128 c S Q q q
0.9653 0.89589 0.87529 rg 0.9653 0.89589 0.87529 RG 289.13734 -5.66927 m 289.13734 -5.66927
m 289.13734 21.2601 l 316.06673 21.2601 l 316.06673 -5.66927 l h 316.06673 21.2601 m f 0 g 0
G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 235.2786 -32.59865 m 235.2786
-32.59865 m 235.2786 -5.66927 l 262.20798 -5.66927 l 262.20798 -32.59865 l h 262.20798
-5.66927 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 235.2786
-5.66927 m 235.2786 -5.66927 m 235.2786 21.2601 l 262.20798 21.2601 l 262.20798 -5.66927 l h
262.20798 21.2601 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG
235.2786 21.2601 m 235.2786 21.2601 m 235.2786 48.18947 l 262.20798 48.18947 l 262.20798
21.2601 l h 262.20798 48.18947 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903
0.54903 RG 262.20798 -32.59865 m 262.20798 -32.59865 m 262.20798 -5.66927 l 289.13734
-5.66927 l 289.13734 -32.59865 l h 289.13734 -5.66927 m S 0 g 0 G Q q 0.54903 0.54903
0.54903 rg 0.54903 0.54903 0.54903 RG 262.20798 -5.66927 m 262.20798 -5.66927 m 262.20798
21.2601 l 289.13734 21.2601 l 289.13734 -5.66927 l h 289.13734 21.2601 m S 0 g 0 G Q q
0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 262.20798 21.2601 m 262.20798 21.2601
m 262.20798 48.18947 l 289.13734 48.18947 l 289.13734 21.2601 l h 289.13734 48.18947 m S 0 g
0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 289.13734 -32.59865 m
289.13734 -32.59865 m 289.13734 -5.66927 l 316.06673 -5.66927 l 316.06673 -32.59865 l h
316.06673 -5.66927 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG
289.13734 -5.66927 m 289.13734 -5.66927 m 289.13734 21.2601 l 316.06673 21.2601 l 316.06673
-5.66927 l h 316.06673 21.2601 m S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903
0.54903 RG 289.13734 21.2601 m 289.13734 21.2601 m 289.13734 48.18947 l 316.06673 48.18947 l
316.06673 21.2601 l h 316.06673 48.18947 m S 0 g 0 G Q q 0.76863 0.30588 0.16864 rg 0.76863
0.30588 0.16864 RG 0.79701 w 289.13734 -5.66927 m 289.13734 -5.66927 m 289.13734 21.2601 l
316.06673 21.2601 l 316.06673 -5.66927 l h 316.06673 21.2601 m S 0 g 0 G Q q 0.54903 0.54903
0.54903 rg 0.54903 0.54903 0.54903 RG 318.33453 -19.13417 m 327.17622 -19.13417 l S q 1.0
0.0 0.0 1.0 325.45804 -19.13417 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178
0.0 l 0.64343 -1.34572 l h B Q Q 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903
0.54903 RG 318.33453 7.79518 m 327.17622 7.79518 l S q 1.0 0.0 0.0 1.0 325.45804 7.79518 cm
q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 0 g
0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 318.33453 34.72458 m 327.17622
34.72458 l S q 1.0 0.0 0.0 1.0 325.45804 34.72458 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343
1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 0 g 0 G Q q 0.54903 0.54903 0.54903 rg
0.54903 0.54903 0.54903 RG 248.74306 -34.86642 m 248.74306 -42.2907 l S q 0.0 -1.0 1.0 0.0
248.74306 -40.57251 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343
-1.34572 l h B Q Q 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG
275.67244 -34.86642 m 275.67244 -42.2907 l S q 0.0 -1.0 1.0 0.0 275.67244 -40.57251 cm q [ ]
0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 0 g 0 G Q
q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 302.60184 -34.86642 m 302.60184
-42.2907 l S q 0.0 -1.0 1.0 0.0 302.60184 -40.57251 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343
1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 0 g 0 G Q q 0.0549 0.35294 0.36078 RG q
0.0549 0.35294 0.36078 RG 351.59293 -44.50755 m 336.10005 -44.50755 l 334.99957 -44.50755
334.1075 -45.39964 334.1075 -46.5001 c 334.1075 -57.24843 l 334.1075 -58.34889 334.99957
-59.24098 336.10005 -59.24098 c 351.59293 -59.24098 l 352.6934 -59.24098 353.58548 -58.34889
353.58548 -57.24843 c 353.58548 -46.5001 l 353.58548 -45.39964 352.6934 -44.50755 351.59293
-44.50755 c h 334.1075 -59.24098 m S Q Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903
0.54903 RG 343.84648 -35.43349 m 343.84648 -41.24438 l S q 0.0 -1.0 1.0 0.0 343.84648
-39.5262 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l
h B Q Q 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG 316.63379
-51.87427 m 330.84433 -51.87427 l S q 1.0 0.0 0.0 1.0 329.12614 -51.87427 cm q [ ] 0.0 d 0 j
4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 0 g 0 G Q q 0.76863
0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 0.79701 w 329.6731 1.55887 m 329.6731 1.55887
m 329.6731 14.03152 l 357.16951 14.03152 l 357.16951 1.55887 l h 357.16951 14.03152 m S 0 g
0 G Q q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 0.79701 w 290.69623 -58.1106 m
290.69623 -58.1106 m 290.69623 -45.63835 l 314.50743 -45.63835 l 314.50743 -58.1106 l h
314.50743 -45.63835 m S 0 g 0 G Q Q Q n Q 0 g 0 G Q}}

\expandafter\def\csname paths8\endcsname{\pdfliteral page{%
q 1 0 0 1 119.428 348.476 cm q 0 G 0 g 0.3985 w q q q 0.81882 0.86197 0.92062 rg 0.81882
0.86197 0.92062 RG 26.78773 50.00377 m 26.78773 55.66365 l 28.18741 56.04141 l 29.58708
56.43164 l 30.98676 56.83772 l 32.38646 57.26035 l 33.78613 57.69696 l 35.1858 58.14511 l
36.58548 58.61006 l 37.98515 59.08685 l 39.38484 59.57487 l 40.78452 60.0747 l 42.18419
60.58453 l 43.58386 61.10555 l 44.98355 61.63123 l 46.38324 62.16689 l 47.78291 62.70691 l
49.18259 63.25128 l 50.58226 63.79846 l 51.98195 64.34999 l 53.38162 64.89717 l 54.7813
65.44403 l 56.18097 65.98624 l 57.58064 66.52376 l 58.98035 67.05475 l 60.38002 67.57576 l
61.7797 68.08527 l 63.17937 68.58073 l 64.57904 69.06189 l 65.97873 69.52904 l 67.3784
69.9775 l 68.77808 70.40479 l 70.17775 70.81088 l 71.57744 71.19362 l 72.97713 71.55052 l
74.3768 71.88126 l 75.77647 72.18428 l 77.17615 72.45895 l 78.57582 72.70062 l 79.97551
72.91208 l 81.37518 73.09053 l 81.39679 50.00377 l h f 0 g 0 G Q q 0.17647 0.37256 0.63922
rg 0.17647 0.37256 0.63922 RG 0.79701 w 26.78773 55.66365 m 29.06622 56.28587 l 31.34473
56.9455 l 33.62321 57.64526 l 35.9017 58.38242 l 38.18019 59.15225 l 40.4587 59.9573 l
42.73718 60.78851 l 45.01567 61.64307 l 47.29416 62.51662 l 49.57266 63.40387 l 51.85115
64.2983 l 54.12964 65.18805 l 56.40811 66.07343 l 58.68661 66.9445 l 60.9651 67.7894 l
63.24359 68.60411 l 65.52208 69.3811 l 67.80058 70.10892 l 70.07907 70.78285 l 72.35756
71.39543 l 74.63605 71.94012 l 76.91455 72.40756 l 79.19304 72.79716 l 81.47153 73.10237 l
83.75002 73.32066 l 86.02852 73.44742 l 88.307 73.47484 l 90.5855 73.42375 l 92.86398
73.27365 l 95.14249 73.03166 l 97.42097 72.70529 l 99.69946 72.29701 l 101.97795 71.8087 l
104.25645 71.24533 l 106.53494 70.61841 l 108.81343 69.92798 l 111.09192 69.18616 l
113.37042 68.39981 l 115.64891 67.57576 l 117.9274 66.7237 l 120.20589 65.85014 l 122.48439
64.96288 l 124.76288 64.06847 l 127.04137 63.1784 l 129.31985 62.29364 l 131.59836 61.42476
l 133.87683 60.57518 l 136.15532 59.75114 l 138.4338 58.95482 l 140.71231 58.19214 l
142.9908 57.46182 l 145.26929 56.7742 l 147.54778 56.12395 l 149.82628 55.51355 l 152.10477
54.94519 l 154.38326 54.41951 l 156.66176 53.93086 l 158.94025 53.48521 l 161.21873 53.0763
l 163.49722 52.7054 l 165.77573 52.37248 l 168.05421 52.06946 l 170.3327 51.79945 l
172.61119 51.55746 l 174.8897 51.34384 l 177.16818 51.15355 l 179.44667 50.98694 l 181.72516
50.8415 l 184.00366 50.71475 l 186.28215 50.6045 l 188.56064 50.51045 l 190.83913 50.42824 l
193.11763 50.35785 l 195.39612 50.299 l 197.6746 50.2476 l 199.9531 50.20587 l 202.2316
50.16975 l 204.51009 50.13954 l 206.78857 50.11464 l 209.06706 50.09377 l 211.34555 50.07663
l 213.62404 50.06232 l 215.90253 50.05078 l 218.18102 50.04114 l 220.45952 50.03366 l
222.738 50.02711 l 225.0165 50.02213 l 227.29498 50.01839 l 229.57349 50.01497 l S 0 g 0 G Q
q 0.17647 0.37256 0.63922 rg 0.17647 0.37256 0.63922 RG 0.79701 w 26.78773 50.00377 m
26.78773 55.6571 l S 0 g 0 G Q 7.65355 50.00377 m 247.59409 50.00377 l S q 1.0 0.0 0.0 1.0
245.8759 50.00377 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l 1.8178 0.0 l 0.64343
-1.34572 l h B Q Q 26.78773 51.22829 m 26.78773 48.77925 l S 81.39679 51.22829 m 81.39679
48.77925 l S 229.61028 51.22829 m 229.61028 48.77925 l S Q q 7.65355 26.5327 m 247.59409
26.5327 l S q 1.0 0.0 0.0 1.0 245.8759 26.5327 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343
1.34572 l 1.8178 0.0 l 0.64343 -1.34572 l h B Q Q q 1.19553 w 0.0549 0.35294 0.36078 rg
0.0549 0.35294 0.36078 RG 51.66254 26.5327 m 229.61028 26.5327 l S 0 g 0 G Q 51.66254
27.75722 m 51.66254 25.30818 l S 229.61028 27.75722 m 229.61028 25.30818 l S q 0.76863
0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 118.82314 26.5327 m 121.01495 26.5327 m
121.01495 27.74321 120.03365 28.72452 118.82314 28.72452 c 117.61264 28.72452 116.63133
27.74321 116.63133 26.5327 c 116.63133 25.3222 117.61264 24.3409 118.82314 24.3409 c
120.03365 24.3409 121.01495 25.3222 121.01495 26.5327 c h 118.82314 26.5327 m f 0 g 0 G Q Q
q q 0.9491 0.84729 0.8171 rg 0.9491 0.84729 0.8171 RG 76.53676 -11.2254 m 76.53676 -10.89592
l 78.58109 -10.82616 l 80.62541 -10.74644 l 82.66975 -10.65363 l 84.7141 -10.54526 l
86.75842 -10.41913 l 88.80276 -10.27556 l 90.84709 -10.10864 l 92.89143 -9.92053 l 94.93578
-9.70503 l 96.9801 -9.46461 l 99.02444 -9.19334 l 101.06879 -8.89282 l 103.11311 -8.55522 l
105.15744 -8.18681 l 107.2018 -7.77946 l 109.24612 -7.33725 l 111.29045 -6.85638 l 113.3348
-6.33662 l 115.37914 -5.7801 l 117.42346 -5.18651 l 119.46779 -4.55806 l 121.51215 -3.89658
l 123.55647 -3.20428 l 125.6008 -2.48488 l 127.64516 -1.74399 l 129.68948 -0.98381 l
131.73381 -0.21208 l 133.77815 0.56772 l 135.8225 1.34535 l 137.86682 2.11551 l 139.91116
2.87166 l 141.9555 3.60477 l 143.99983 4.3089 l 146.04417 4.9741 l 148.0885 5.59479 l
150.13284 6.16096 l 152.17719 6.6689 l 154.22151 7.11113 l 156.26585 7.48172 l 156.28804
-11.2254 l h f 0 g 0 G Q q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 0.79701 w
76.53676 -10.89592 m 78.25642 -10.838 l 79.97609 -10.77385 l 81.69576 -10.70004 l 83.41544
-10.61656 l 85.1351 -10.51971 l 86.85478 -10.41321 l 88.57445 -10.29082 l 90.29411 -10.15503
l 92.01378 -10.00398 l 93.73346 -9.8352 l 95.45314 -9.6471 l 97.1728 -9.43938 l 98.89249
-9.21265 l 100.61214 -8.96257 l 102.33182 -8.68883 l 104.05148 -8.39049 l 105.77116 -8.06847
l 107.49083 -7.71936 l 109.21051 -7.34503 l 110.93018 -6.94359 l 112.64984 -6.51508 l
114.36952 -6.061 l 116.08919 -5.5783 l 117.80887 -5.07222 l 119.52853 -4.53874 l 121.2482
-3.98378 l 122.96786 -3.40608 l 124.68755 -2.80878 l 126.40721 -2.1962 l 128.12689 -1.56555
l 129.84657 -0.92369 l 131.56622 -0.27592 l 133.2859 0.37962 l 135.00557 1.03487 l 136.72525
1.68668 l 138.44492 2.33258 l 140.1646 2.96477 l 141.88425 3.57954 l 143.60393 4.17499 l
145.32361 4.74489 l 147.04327 5.28429 l 148.76295 5.7885 l 150.48262 6.25221 l 152.20229
6.67482 l 153.92195 7.05135 l 155.64163 7.37679 l 157.3613 7.64865 l 159.08098 7.86572 l
160.80064 8.02673 l 162.52031 8.12762 l 164.23999 8.16376 l 165.95966 8.14882 l 167.67934
8.06908 l 169.399 7.92955 l 171.11868 7.73367 l 172.83833 7.48172 l 174.55801 7.17528 l
176.27768 6.81839 l 177.99736 6.41292 l 179.71704 5.96289 l 181.4367 5.4724 l 183.15637
4.94482 l 184.87604 4.38832 l 186.59572 3.80066 l 188.31538 3.19182 l 190.03506 2.56335 l
191.75471 1.92336 l 193.4744 1.27373 l 195.19406 0.61816 l 196.91374 -0.03737 l 198.63342
-0.68887 l 200.35309 -1.3329 l 202.07275 -1.96698 l 203.79242 -2.58766 l 205.5121 -3.19058 l
207.23177 -3.7745 l 208.95145 -4.3388 l 210.67111 -4.88007 l 212.39078 -5.3961 l 214.11046
-5.88661 l 215.83012 -6.35188 l 217.5498 -6.79036 l 219.26947 -7.20146 l 220.98915 -7.58545
l 222.7088 -7.94421 l 224.42848 -8.2759 l 226.14815 -8.58234 l 227.86783 -8.86542 l 229.5875
-9.12358 l S 0 g 0 G Q q 0.76863 0.30588 0.16864 rg 0.76863 0.30588 0.16864 RG 0.79701 w
76.53676 -11.2254 m 76.53676 -10.89873 l S 0 g 0 G Q 7.65355 -11.2254 m 247.59409 -11.2254 l
S q 1.0 0.0 0.0 1.0 245.8759 -11.2254 cm q [ ] 0.0 d 0 j 4.21463 0.0 m 0.64343 1.34572 l
1.8178 0.0 l 0.64343 -1.34572 l h B Q Q 76.53676 -10.00089 m 76.53676 -12.44992 l S
156.28804 -10.00089 m 156.28804 -12.44992 l S 229.61028 -10.00089 m 229.61028 -12.44992 l S
Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903 0.54903 RG [ 2.98883 1.99255 ] 0.0 d 81.39679
50.00377 m 118.82314 26.5327 l S 0 g 0 G Q q 0.54903 0.54903 0.54903 rg 0.54903 0.54903
0.54903 RG [ 2.98883 1.99255 ] 0.0 d 156.28804 -11.2254 m 118.82314 26.5327 l S 0 g 0 G Q Q
n Q 0 g 0 G Q}}

\begin{document}

\Page{}
\Center{73.855}{\LARGE\bfseries\color{ink}\TitleText}
\Center{93.946}{\large Contributed by: Alexey Balitskiy and Dmitry Krachun}

\Narrow{117.323}{\textbf{AI use statement.} The proof was found by GPT-6.3 Astra (OpenAI), and the exposition
was written by Claude Fable 5.2 (Anthropic). We
have read and understood the proof but have not edited the exposition. We take neither
credit nor responsibility for the mathematical content of this manuscript.}

\Narrow{171.539}{\textbf{Abstract.}\hspace{.613em}If planks cover a convex body, then their widths, each measured relative to
the width of the body in the same direction, add up to at least one. This is a detailed,
illustrated account of a proof by integration. Each plank gets three letters (below, above,
undecided), and each of the $3^n$ words in these letters gets an integral of a log-concave
density over a box. The trivial word has integral $1$; when the planks cover, the $2^n$ words
without undecided letters have integrals that tend to infinity. Log-concavity gives one
inequality for each word, an identity for the three letters of a plank ties these inequalities
together along the lines of the $3\times\cdots\times3$ array of words, and a suitable combination of all
of them is the theorem.}

\Heading[18.435]{304.382}{1}{The theorem}
\Text{326.190}{A \emph{plank} is the closed region between two parallel hyperplanes, $P=\{z\in\R^d:\ \ell\le f(z)\le u\}$,
where $f$ is a nonconstant affine function and $\ell\le u$. Its width is measured relative to a convex
body $K$: the \emph{relative width} of $P$ is the width of $P$ divided by the width of $K$ in the same direction
(Figure~\Fig{1}a).}

\Text{391.521}{\TheoremHead{Theorem}{1}{}Let $K\subset\R^d$ be compact and convex with nonempty interior. Suppose that the planks}
\Display{416.571}{P_i=\{z:\;\ell_i\le f_i(z)\le u_i\},\qquad 1\le i\le n,}
\Text{441.621}{\itshape cover $K$, where $\ell_i\le u_i$ and the $f_i$ are nonconstant affine functions. Then their relative widths satisfy}
\Display{473.319}{\sum_{i=1}^n p_i\;\ge\;1,\qquad
  \text{\itshape where}\quad p_i=\frac{u_i-\ell_i}{\max_K f_i-\min_K f_i}\,.}

\Text{505.971}{\Indent The bound is sharp for every $K$ and every $n$: cut $K$ into $n$ slices by parallel hyperplanes.
The inequality was asked for by Bang~\Cite{3} in 1951, when he proved the corresponding statement
for absolute widths, Tarski's plank problem. Ball~\Cite{2} proved it for centrally symmetric bodies,
and Bakaev and Yehudayoff~\Cite{1} obtained the lower bound $2/(1+\sqrt d)$ for general $K$.}

\Text{577.597}{\Lead{The idea}Choose a side of each plank, below or above, and look for a point of $K$ that lies
beyond all the chosen sides. If the planks cover $K$, each of these $2^n$ searches fails. We attach to
every search an integral $W$ that is large when the search fails. We also allow the choice for\Carry}

\Diagram{1}{615.768}
\Caption{746.786}{1}{(a) The relative width of a plank $P=\{\ell\le f\le u\}$ is the ratio of the two marked lengths.
(b) Three planks covering $K$, of relative widths about $0.46$, $0.33$ and $0.46$. The theorem says that such
numbers always add up to at least $1$.}
\EndPage

\Page{Three letters for each plank}
\Text{78.149}{some planks to be left open, which gives $3^n$ integrals in all; the one with every choice open
equals $1$. The heart of the proof is an inequality between these integrals, valid for any planks
at all:}
\Display{122.360}{1+\sum_{\text{complete choices }\omega}\frac{1}{W_\omega}
 \ \ge\ \frac{1}{p_1+\cdots+p_n}\,.}
\Text{152.789}{For a cover the integrals $W_\omega$ are infinite in the limit, and the theorem follows. Figure~\Fig{2} shows
how the argument is organized, and the notation is collected in a table at the end of the paper.}

\Diagram{2}{172.884}
\Caption{304.763}{2}{The structure of the proof. Sections~\Sec{2}--\Sec{4} set up the letters, the words and their integrals,
Sections~\Sec{5} and~\Sec{6} prove the theorem assuming Proposition~\Th{3}, and Section~\Sec{7} proves Proposition~\Th{3}.}

\Heading{361.179}{2}{Three letters for each plank}
\Text{380.724}{We assume that all planks have positive width, $u_i>\ell_i$; planks of width zero are dealt with at
the end of Section~\Sec{6}. Measure the position of a point across the $i$-th plank in units of the width
of the plank:}
\Display{428.884}{\theta_i(z)=\frac{f_i(z)-\ell_i}{u_i-\ell_i}\,.}
\Text{454.365}{So $P_i=\{0\le\theta_i\le 1\}$; points with $\theta_i<0$ lie below the plank and points with $\theta_i>1$ lie above
it. We attach to the plank three affine functions, one for each of the letters $-$, $0$, $+$:}
\Display{493.506}{Y_{i,-}=-\theta_i,\qquad Y_{i,0}=1,\qquad Y_{i,+}=\theta_i-1.}
\Text{518.556}{The functions $Y_{i,-}$ and $Y_{i,+}$ tell us how far a point lies beyond the lower and the upper side
of the plank: $Y_{i,-}(z)>0$ exactly when $z$ lies strictly below the plank, and $Y_{i,+}(z)>0$ exactly
when $z$ lies strictly above it (Figure~\Fig{3}). The letter $0$ stands for “no side chosen yet”. Its function
is constant, and the value $1$ is chosen so that the three functions cancel. Write $S=\{-,0,+\}$
for the set of letters and}
\Display{589.011}{t_{i,s}=\max_K Y_{i,s}\qquad(s\in S).}
\Text{613.010}{Thus $t_{i,0}=1$, while $t_{i,-}=-\min_K\theta_i$ and $t_{i,+}=\max_K\theta_i-1$ say how far $K$ sticks out below
and above the plank, in plank widths.}

\factsframe
\Fact{653.226}{A}{$Y_{i,-}(z)+Y_{i,0}(z)+Y_{i,+}(z)=0$ for every point $z$.}
\Fact{674.789}{B}{$t_{i,-}+t_{i,0}+t_{i,+}=\max_K\theta_i-\min_K\theta_i=1/p_i$.\quad(The width of $K$, measured in plank
widths, is $1/p_i$. It splits into the part below the plank, the plank itself, and the part
above.)}
\Fact{724.535}{C}{If the planks cover $K$, then every $z\in K$ lies in some plank $P_i$, and for this $i$ both
$Y_{i,-}(z)\le 0$ and $Y_{i,+}(z)\le 0$.}
\Text{765.002}{These three facts are all that we shall use about the planks and the body.}
\EndPage

\Page{Words and their integrals}
\Diagram{3}{60.144}
\Caption{216.118}{3}{(a) The coordinate $\theta_i$ runs across the plank $P_i=\{0\le\theta_i\le 1\}$. The body $K$ sticks out by $t_{i,-}$
below and $t_{i,+}$ above, so its width is $t_{i,-}+1+t_{i,+}=1/p_i$ plank widths. (b) The three functions of the
plank, as functions of $\theta_i$; they add up to zero. Outside the plank exactly one of $Y_{i,-}$ and $Y_{i,+}$ is positive,
and inside the plank neither is. The maxima over $K$ are attained at the two ends.}

\Heading[13.054]{284.150}{3}{Warm-up: one plank}
\Text{303.696}{For a single plank the theorem is obvious, but the following proof of it already has the shape
of the general argument. Drop the index $i$, fix a number $T>0$, and attach to each letter $s$ the
integral}
\Display{352.033}{W_s=\int_0^{T_s} e^{-t_s x}\dd x,\qquad
  \text{where}\quad T_0=\infty,\quad T_-=T_+=T.}
\Text{376.105}{Since $t_0=1$, we have $W_0=1$.}
\Text{393.185}{\Step{Step 1: an inequality for each letter}For every letter, $t_s\,W_s\le 1$. Indeed $t_0W_0=1$; for a sign $s$
with $t_s>0$ we get $t_sW_s=1-e^{-t_sT}<1$; and if $t_s\le 0$ there is nothing to prove.}
\Text{424.356}{\Step[.946em]{Step 2: adding up along the plank}Divide by $W_s>0$ and add the three inequalities. By
fact~(B),}
\Equation[-.001]{456.876}{3.1}{\frac{1}{p}=t_0+t_-+t_+\ \le\ 1+\frac{1}{W_-}+\frac{1}{W_+}\,.}
\Text{486.946}{\Step[.862em]{Step 3: the cover}If the plank covers $K$, then $t_-\le0$ and $t_+\le0$ by fact (C). So $e^{-t_{\pm}x}\ge1$ and
$W_\pm\ge T$. Letting $T\to\infty$ in \Eq{3.1} gives $1/p\le1$.}

\Text{521.105}{\Indent For $n$ planks the same three steps appear. The letters become \emph{words}, and every word gets
an integral over a box. Step 3 becomes Proposition~\Th{2}. Step 1 becomes an inequality between
the integral of a word and the integrals over the faces of its box (Proposition~\Th{3}); it comes
from log-concavity. Step 2 uses facts (A) and (B) along the lines of an array (Proposition~\Th{4}),
and needs a bookkeeping device, because a word now interacts with several planks at once
(Section~\Sec{6}). The outcome is \Eq{3.1} with $p$ replaced by $p_1+\cdots+p_n$ and the two signs by the $2^n$
choices of signs.}

\Heading{639.029}{4}{Words and their integrals}
\Text{659.606}{A \emph{word} is a string $\sigma=(\sigma_1,\ldots,\sigma_n)$ of letters, one for each plank: $\sigma_i=-$ or $+$ picks a side of the
$i$-th plank, and $\sigma_i=0$ leaves the choice open. There are $3^n$ words, and it helps to picture them
as the cells of a $3\times\cdots\times3$ array (Figure~\Fig{4}). Three kinds of words will play different roles:}
\Bullet{704.868}{the \emph{zero word} $\zeroword=(0,\ldots,0)$;}
\Bullet{724.438}{the $2^n$ \emph{complete words}, which have no zeros; we write $\Omega=\{-,+\}^n$ for this set;}
\Bullet{744.009}{all the others, the \emph{intermediate words}.}
\Text{761.089}{For a word $\sigma$, an index $i$ and a letter $s$, let $\sigma^{\,i\leftarrow s}$ be the word obtained from $\sigma$ by replacing its
$i$-th letter by $s$. The three words $\sigma^{\,i\leftarrow -},\mskip2.25mu\sigma^{\,i\leftarrow 0},\mskip2.25mu\sigma^{\,i\leftarrow +}$ form the \emph{$i$-line} through $\sigma$.}
\EndPage

\Page{Words and their integrals}
\Diagram{4}{60.144}
\Caption{265.593}{4}{The $3^2=9$ words for two planks, with the box $Q_\sigma$ of each word drawn inside its cell ($x_1$
horizontal, $x_2$ vertical). For $n$ planks the array is $n$-dimensional, and the complete words are its $2^n$
corners.}

\Text{318.263}{\Lead{The integral of a word}Fix $T>0$. To a word $\sigma$ we attach the function}
\Display{347.236}{H_\sigma(x)=\max_{z\in K}\ \sum_{i=1}^n x_i\,Y_{i,\sigma_i}(z),\qquad x\in\R^n,}
\Text{378.967}{the density $\rho_\sigma=e^{-H_\sigma}$, and the box}
\Display{408.235}{Q_\sigma=\prod_{i=1}^n[0,T_i],\qquad\text{where}\quad
  T_i=T\ \text{ if }\sigma_i\text{ is a sign},\qquad T_i=\infty\ \text{ if }\sigma_i=0.}
\Text{438.387}{The \emph{integral of the word} is}
\Display{456.031}{W_\sigma=\int_{Q_\sigma}\rho_\sigma(x)\dd x.}
\Text{480.331}{We shall use three simple properties of $H_\sigma$.}

\ListText{497.411}{H1}{It is a maximum of linear functions of $x$. So it is convex, and $H_\sigma(x+y)\le H_\sigma(x)+H_\sigma(y)$
and $H_\sigma(\lambda x)=\lambda H_\sigma(x)$ for $\lambda\ge0$.}
\ListText{531.652}{H2}{It is Lipschitz: $|H_\sigma(x)-H_\sigma(y)|\le C\sum_i|x_i-y_i|$, where $C$ is a bound for all the functions
$|Y_{i,s}|$ on $K$.}
\ListText{565.894}{H3}{Zero letters split off. Since $Y_{i,0}=1$,}
\ListDisplay{588.443}{H_\sigma(x)=\sum_{i:\,\sigma_i=0}x_i\ +\ 
 \max_{z\in K}\sum_{i:\,\sigma_i\ne0}x_i\,Y_{i,\sigma_i}(z).}
\Block{105.011}{621.126}{417.98bp}{So every zero letter contributes the factor $e^{-x_i}$ to the density $\rho_\sigma$, and the factor
$\int_0^\infty e^{-x_i}dx_i=1$ to the integral $W_\sigma$.}
\Text{654.796}{In particular $W_{\zeroword}=1$. If $\sigma$ has a single sign $s$, at position $i$, then $W_\sigma=\int_0^T e^{-t_{i,s}x}\dd x$; these are
the integrals of the warm-up.}

\Text{697.846}{\Lead{Complete words detect the cover}For a complete word $\omega$, the integral $W_\omega$ tests whether
some point of $K$ lies beyond all the sides chosen by $\omega$. If $z$ is such a point, then all the numbers
$Y_{i,\omega_i}(z)$ are positive, $H_\omega(x)\ge\sum_i x_iY_{i,\omega_i}(z)$, the density decays exponentially in every direction,
and $W_\omega$ stays bounded as $T$ grows. In a cover there is no such point, and the opposite happens.}

\Text{763.177}{\Named{Proposition}{2}{The cover}If the planks cover $K$, then for every complete word $\omega$ the integral $W_\omega$
grows at least linearly in $T$. In particular, $W_\omega\to\infty$ as $T\to\infty$.}
\EndPage

\Page{The faces of a box}
\Diagram{5}{60.144}
\Caption{208.265}{5}{The proof of Proposition~\Th{2}. (a) In a cover, the image $S_\omega$ of $K$ under $z\mapsto(Y_{i,\omega_i}(z))_i$ misses the
open positive orthant, so some vector $q\ge0$ separates the two. (b) The density $\rho_\omega$ does not decrease in
the direction $q$. So each of the unit cubes $U_k=kq+[0,1]^n$ carries at least the mass of $U_0$, and about $T$
of them fit into the box.}

\Text{273.987}{\Proof Fix $\omega$ and let $S_\omega=\{(Y_{1,\omega_1}(z),\ldots,Y_{n,\omega_n}(z)):z\in K\}\subset\R^n$. This set is convex, being an
affine image of $K$, and by fact (C) it does not meet the open orthant $(0,\infty)^n$ (Figure~\Fig{5}a). Disjoint
convex sets can be separated by a hyperplane: there is a nonzero $q\in\R^n$ with $q\cdot y\le q\cdot y'$ for
all $y\in S_\omega$ and $y'\in(0,\infty)^n$. The right-hand side is bounded below on the orthant only if all
$q_i\ge0$, and then its infimum is $0$. Hence}
\Display{354.757}{q\ge0,\qquad q\ne0,\qquad H_\omega(q)=\max_{y\in S_\omega}q\cdot y\ \le\ 0.}
\Text{385.504}{Scale $q$ so that its largest coordinate is $1$. By (H1), $H_\omega(x+kq)\le H_\omega(x)+k\,H_\omega(q)\le H_\omega(x)$ for
$k\ge0$, that is, $\rho_\omega(x+kq)\ge\rho_\omega(x)$. So each cube $U_k=kq+[0,1]^n$, $k=0,1,2,\ldots,$ carries at least
the mass $m=\int_{[0,1]^n}\rho_\omega>0$ of the unit cube $U_0$ (Figure~\Fig{5}b). These cubes have disjoint interiors,
because in a coordinate with $q_i=1$ they occupy the intervals $[k,k+1]$, and $U_k\subset[0,T]^n$ as
soon as $k+1\le T$. Therefore $W_\omega\ge\lfloor T\rfloor\,m$, which tends to infinity with $T$.}
\Finish{443.374}

\Text{466.323}{\ink{\textbf{Remark} (An example)\textbf{.}}\enspace Let $K=[0,1]$ be covered by $P_1=[0,\frac12]$ and $P_2=[\frac12,1]$, so that
$\theta_1(z)=2z$ and $\theta_2(z)=2z-1$. The word $\omega=(+,-)$ looks for a point above $P_1$ and below
$P_2$. Its functions are $Y_{1,+}(z)=2z-1$ and $Y_{2,-}(z)=1-2z$, hence $H_\omega(x)=\max_{0\le z\le1}(x_1-
x_2)(2z-1)=|x_1-x_2|$. The density $e^{-|x_1-x_2|}$ is constant along the diagonal, so $q=(1,1)$, and
$W_\omega$ grows like $2T$.}

\Heading{556.064}{5}{The faces of a box}
\Text{575.610}{Fix a word $\sigma$. Besides $W_\sigma$ we need the integrals of its density over the faces of the box $Q_\sigma$ that
pass through the corner $0$:}
\FaceRow{617.735}{A_i(\sigma)}{\int_{Q_\sigma\cap\{x_i=0\}}\rho_\sigma}
  {(a facet: an $(n-1)$-dimensional integral),}
\FaceRow{645.969}{A_{ij}(\sigma)}{\int_{Q_\sigma\cap\{x_i=x_j=0\}}\rho_\sigma\quad(i\ne j)}
  {(an $(n-2)$-dimensional integral),}
\FaceRow{675.335}{B_i(\sigma)}{\int_{Q_\sigma\cap\{x_i=0\}}\rho_\sigma\;\partial_i^+H_\sigma}
  {(the same facet, with a weight).}
\Text{706.813}{Here $\partial_i^+H(x)=\lim_{t\downarrow0}\big(H(x+te_i)-H(x)\big)/t$ is the derivative of $H$ in the direction of the $i$-th
unit vector $e_i$, taken from the right. It exists because $H$ is convex, and $|\partial_i^+H|\le C$ by (H2).
An integral over a single point means the value at that point; for example $A_{12}=\rho_\sigma(0)=1$
when $n=2$. All these numbers are finite, and the $A_i$ and $A_{ij}$ are positive. Since $\rho=e^{-H}$
changes at the rate $-\rho\,\partial_i^+H$ when one moves into the box from the facet $\{x_i=0\}$, the number
$B_i$ measures how fast the density decays behind that facet.}
\EndPage

\Page{The faces of a box}
\Text{78.149}{\Named{Proposition}{3}{One inequality for each word}For every word $\sigma$ and every vector $v\in\R^n$,}
\Equation[-.003]{108.526}{5.1}{\Big(\sum_i A_i(\sigma)\,v_i\Big)^2\;\ge\;
 W_\sigma\,\Big(\sum_i B_i(\sigma)\,v_i^2+\sum_{i\ne j} A_{ij}(\sigma)\,v_i v_j\Big).}
\Text{144.036}{\Indent For $n=1$ this is Step 1 of the warm-up: there $A=\rho(0)=1$ and $B=t_s$, and \Eq{5.1} reads
$v^2\ge W_s\,t_s\,v^2$.}

\Diagram{6}{162.756}
\Caption{342.846}{6}{(a) The integral $F_\sigma(a)$ over the part of the box with $x\ge a$, for $n=2$. Moving the corner from
$0$ to $a$ removes two slabs behind the facets (thick lines) and they overlap near the corner. This explains
the three kinds of terms in \Eq{5.2}. (b) When $v$ has coordinates of both signs, the points $tv$ are not corners
of sub-boxes. The proof in Section~\Sec{7} uses the chord from $tv^-$ to $tv^+$ instead.}

\Text{421.479}{\Lead{Where the inequality comes from}Cut the box down by moving its corner from $0$ to a point
$a$, and let $F_\sigma(a)=\int_{Q_\sigma\cap\{x\ge a\}}\rho_\sigma$ be the integral over what is left (Figure~\Fig{6}a). So $F_\sigma(0)=W_\sigma$.
Moving the corner removes, for each $i$, a slab of thickness $a_i$ behind the facet $\{x_i=0\}$. To first
order the slab has mass $A_i a_i$. To second order there are two corrections: inside the slab the
density decays, which changes its mass by $-\frac12 B_i a_i^2$, and two slabs overlap in a region of mass
$A_{ij}a_i a_j$, which has been removed twice. So}
\Equation{524.467}{5.2}{F_\sigma(a)\ \approx\ W_\sigma-\sum_i A_i a_i
 +\frac12\sum_i B_i a_i^2+\frac12\sum_{i\ne j}A_{ij}a_i a_j
 \qquad(a\ge0\text{ small}).}
\Text{559.339}{The density $\rho_\sigma$ is log-concave, because $H_\sigma$ is convex, and a theorem of Prékopa~\Cite{4} then says
that $F_\sigma$ is log-concave as well. For a log-concave function $\phi$ of one variable, $\phi\,\phi''\le(\phi')^2$.
Applied to $\phi(t)=F_\sigma(tv)$ and combined with \Eq{5.2}, this is exactly \Eq{5.1}. The precise argument
is given in Section~\Sec{7}; it takes some care, because \Eq{5.2} holds only for $a\ge0$, while $v$ may have
coordinates of both signs.}

\Text{645.056}{\Lead{How the numbers depend on the letters}The inequalities \Eq{5.1} of different words can be
combined because the face integrals of neighbouring words are related.}
\Text{682.205}{\Named{Proposition}{4}{Three words on a line}Let $\sigma$ be a word and $i\ne j$ two indices.}
\Part{699.284}{a}{$A_i(\sigma)$ does not depend on the letter $\sigma_i$, and $A_{ij}(\sigma)$ does not depend on the letters $\sigma_i$ and $\sigma_j$.
Moreover $A_i(\zeroword)=1$.}
\Part{733.942}{b}{$\displaystyle\sum_{s\in S}B_i(\sigma^{\,i\leftarrow s})\;\ge\;0$.}
\Part{769.414}{c}{If all letters of $\sigma$ other than the $i$-th are zeros, then
$\displaystyle\sum_{s\in S}B_i(\sigma^{\,i\leftarrow s})=\frac{1}{p_i}$.}
\EndPage

\Page{Summing over the array}
\Text{78.149}{\Proof\kern-.36bp(a) On the facet $\{x_i=0\}$ the term $x_iY_{i,\sigma_i}(z)$ is absent from $H_\sigma$, and the facet itself, the
product of the intervals $[0,T_j]$ with $j\ne i$, is determined by the other letters. So neither the
facet nor the density on it involves $\sigma_i$. The same argument applies to $\{x_i=x_j=0\}$. For the
zero word the density on the facet is $\prod_{j\ne i}e^{-x_j}$, whose integral is $1$.}
\Text{134.513}{\hspace*{1.52em}(b) By (a), the three words of the $i$-line share the facet $\{x_i=0\}$ and the density $\rho$ on it.
Let $x$ be a point of this facet and let $z^*\in K$ be a point where the maximum defining $H_\sigma(x)$
is attained; it is the same point for the three words. For each letter $s$ and each $t>0$, the
definition of $H$ as a maximum gives}
\Display{198.514}{H_{\sigma^{\,i\leftarrow s}}(x+te_i)\ \ge\
 \sum_{j\ne i} x_jY_{j,\sigma_j}(z^*)+t\,Y_{i,s}(z^*)
 =H_{\sigma^{\,i\leftarrow s}}(x)+t\,Y_{i,s}(z^*),}
\Text{231.448}{hence $\partial_i^+ H_{\sigma^{\,i\leftarrow s}}(x)\ge Y_{i,s}(z^*)$. Adding the three letters and using fact (A),}
\Display{253.176}{\sum_{s\in S}\partial_i^+ H_{\sigma^{\,i\leftarrow s}}(x)
 \ \ge\ \sum_{s\in S} Y_{i,s}(z^*)=0.}
\Text{283.340}{Multiply by $\rho(x)$ and integrate over the facet.}
\Text{297.431}{\hspace*{1.52em}(c) Let $\tau=\sigma^{\,i\leftarrow s}$ have the letter $s$ at position $i$ and zeros elsewhere. By (H3), $H_\tau(x)=
\sum_{j\ne i} x_j+t_{i,s}\,x_i$ for $x_i\ge0$. So $\partial_i^+H_\tau=t_{i,s}$ on the facet, and the density there is $\prod_{j\ne i}e^{-x_j}$.
Therefore $B_i(\tau)=t_{i,s}$, and the sum over the three letters is $1/p_i$ by fact (B).}
\Finish{325.611}

\Text{348.117}{\Indent By (H3), part (a) can be said more concretely: the face integrals of a word are the integrals
of its neighbours with more zeros, $A_i(\sigma)=W_{\sigma^{\,i\leftarrow 0}}$, and $A_{ij}(\sigma)$ is the integral of the word with
zeros at both positions $i$ and $j$. Note also where the width of the plank has entered, in part (c):
stepping away from the facet $\{x_i=0\}$ picks out the points of $K$ that lie farthest beyond the
chosen side.}

\Heading[18.415]{437.858}{6}{Summing over the array}
\Text{458.435}{Proposition~\Th{3} holds for every word and every vector. So we may choose a vector $v(\sigma)$ for each
of the $3^n$ words, add the $3^n$ inequalities, and try to simplify the sum with Proposition~\Th{4}. Two
things would help.}
\Bullet{503.697}{In the terms $B_i(\sigma)\,v_i(\sigma)^2$ we can use parts (b) and (c), provided that $v_i(\sigma)$ is the same for
the three words of every $i$-line.}
\Bullet{537.801}{In the terms $A_{ij}(\sigma)\,v_i(\sigma)\,v_j(\sigma)$ the coefficient is constant on every $3\times3$ slice in which
only the letters $i$ and $j$ vary. So we would like the sum of $v_i v_j$ over each such slice to be
nonnegative.}
\Text{583.063}{Both wishes are fulfilled if the vectors are made of the line sums of a single array.}

\Text{611.894}{\Lead{Arrays and line sums}An \emph{array} is a function $g\colon S^n\to\R$: one number in each cell of Figure~\Fig{4}.
For an array $g$ and an index $i$, let $D_i g$ be the array of the sums of $g$ along the $i$-lines,}
\Display{647.713}{(D_i g)(\sigma)=g(\sigma^{\,i\leftarrow -})+g(\sigma^{\,i\leftarrow 0})+g(\sigma^{\,i\leftarrow +}).}
\Text{669.441}{This number does not depend on $\sigma_i$. We use Proposition~\Th{3} for the word $\sigma$ with the vector of its
line sums, and give a name to the expression that is squared on the left-hand side of \Eq{5.1}:}
\Display{711.979}{v(\sigma)=\big((D_1g)(\sigma),\ldots,(D_ng)(\sigma)\big),\qquad
 (Lg)(\sigma)=\sum_{i=1}^n A_i(\sigma)\,(D_i g)(\sigma).}
\Text{741.309}{\Named{Proposition}{5}{The sum over all words}For every array $g$,}
\Equation[-.003]{769.748}{6.1}{\sum_{\sigma\in S^n}\frac{(Lg)(\sigma)^2}{W_\sigma}
 \;\ge\;\sum_{i=1}^n\frac{(D_i g)(\zeroword)^2}{p_i}\,.}
\EndPage

\Page{Summing over the array}
\Diagram{7}{60.144}
\Caption{222.175}{7}{The two groupings in the proof of Proposition~\Th{5}. (a) The terms with $B_i$ are grouped along
$i$-lines. (b) The terms with $A_{ij}$ are grouped in slices. In each cell, such as the shaded one, the product
$(D_i g)(D_j g)$ is its row sum times its column sum. Adding the nine products gives (the sum of the row
sums) $\times$ (the sum of the column sums), which is the square of the total $\sum g$.}

\Text{287.477}{\Proof Divide \Eq{5.1} for the word $\sigma$ and the vector $v(\sigma)$ by $W_\sigma$:}
\Display{317.403}{\frac{(Lg)(\sigma)^2}{W_\sigma}\ \ge\
 \sum_i B_i(\sigma)\,(D_i g)(\sigma)^2+\sum_{i\ne j} A_{ij}(\sigma)\,(D_i g)(\sigma)\,(D_j g)(\sigma).}
\Text{350.371}{Now add these inequalities over all words (Figure~\Fig{7}).}
\Text{364.462}{\Indent \emph{The terms with $B_i$.} Fix $i$ and collect the words into $i$-lines. On a line, $D_i g$ is a constant $c$,
so the line contributes $c^2\sum_s B_i(\sigma^{\,i\leftarrow s})$. This is nonnegative by Proposition~\Th{4}(b). For the line
through the zero word it equals $(D_i g)(\zeroword)^2/p_i$ by Proposition~\Th{4}(c).}
\Text{406.735}{\Indent \emph{The terms with $A_{ij}$.} Fix $i\ne j$ and collect the words into slices of nine words that agree
outside the positions $i$ and $j$. On a slice, $A_{ij}$ is constant by Proposition~\Th{4}(a), the row sum $D_i g$
depends only on $\sigma_j$, and the column sum $D_j g$ depends only on $\sigma_i$. Therefore}
\Display{464.424}{\sum_{\sigma_i,\sigma_j}(D_i g)(D_j g)
 =\Big(\sum_{\sigma_j} D_i g\Big)\Big(\sum_{\sigma_i} D_j g\Big)
 =\Big(\sum_{\sigma_i,\sigma_j}g\Big)^2\ \ge\ 0,}
\Text{497.313}{because adding up all the row sums, or all the column sums, gives the total of the slice.}
\Finish{497.313}

\Text{526.366}{\Lead{Choosing the array}The left-hand side of \Eq{6.1} contains the integrals of all the words. We
know two kinds of them: $W_{\zeroword}=1$, and the $W_\omega$ of the complete words, which are large for a
cover. So we want an array $g$ for which $Lg$ vanishes at every intermediate word, that is, in the
white cells of Figure~\Fig{4}.}

\Text{591.697}{\Named{Lemma}{6}{The right array}There is an array $g$ with $Lg=r$, where}
\Display{632.925}{r(\sigma)=\begin{cases}
  1 & \text{\itshape if $\sigma$ is the zero word},\\
  (-1)^{n+1} & \text{\itshape if $\sigma$ is a complete word},\\
  0 & \text{\itshape if $\sigma$ is an intermediate word}.
\end{cases}}

\Text{674.143}{\Proof Use the ordinary inner product of arrays, $\langle f,g\rangle=\sum_\sigma f(\sigma)g(\sigma)$. Since $A_i$ and $D_i g$ are
constant on $i$-lines, grouping the words line by line gives}
\Equation[-.001]{718.098}{6.2}{\langle f,Lg\rangle=\sum_{i=1}^n\ \sum_{i\text{-lines}} A_i\cdot(D_i f)\cdot(D_i g).}
\Text{749.086}{The right-hand side is symmetric in $f$ and $g$. So $L$ is a symmetric matrix, and its range is the
orthogonal complement of its kernel. It remains to show that $r$ is orthogonal to every $f$ with
$Lf=0$.}
\EndPage

\Page{Proof of the inequality for one word}
\Text{78.149}{\Indent Let $Lf=0$. Then \Eq{6.2} with $g=f$ shows that $\sum_i\sum_{i\text{-lines}}A_i\,(D_i f)^2=0$, and since all $A_i$ are
positive, every line sum of $f$ vanishes. In other words, the entry of $f$ at a word with a zero
letter is minus the sum of the two entries obtained by replacing this zero by $-$ and by $+$. Start
from the zero word and resolve its $n$ zeros one after the other. Each step contributes a factor
$-1$, and at the end}
\Display{148.604}{f(\zeroword)=(-1)^n\sum_{\omega\in\Omega} f(\omega).}
\Text{178.599}{Hence $\langle f,r\rangle=f(\zeroword)+(-1)^{n+1}\sum_\omega f(\omega)=0$.}
\Finish{178.599}

\Text{201.656}{\hspace*{0pt}\mbox{\itshape Proof of Theorem~\Th{1}, given Proposition~\Th{3}.}\enspace\kern-.426bp Assume first that all planks have positive width. Fix $T$,
take $g$ from Lemma~\Th{6}, and put $d_i=(D_i g)(\zeroword)$. Since $A_i(\zeroword)=1$,}
\Display{240.797}{d_1+\cdots+d_n=(Lg)(\zeroword)=r(\zeroword)=1.}
\Text{265.847}{Insert $g$ into \Eq{6.1}. On the left only the zero word and the complete words remain, each with
$(Lg)^2=1$; on the right we use the Cauchy--Schwarz inequality $1=(\sum_i d_i)^2\le(\sum_i d_i^2/p_i)(\sum_i p_i)$.
The result is}
\Equation[-.001]{312.498}{6.3}{1+\sum_{\omega\in\Omega}\frac{1}{W_\omega}\ \ge\
 \sum_{i=1}^n \frac{d_i^2}{p_i}\ \ge\ \frac{1}{p_1+\cdots+p_n}\,.}
\Text{340.863}{This holds for every $T>0$ and for any planks of positive width, covering or not. If the
planks cover $K$, let $T\to\infty$: by Proposition~\Th{2} the sum on the left tends to $0$, and we obtain
$p_1+\cdots+p_n\ge1$.}
\Text{383.136}{\Indent Finally, if some planks have width zero, replace every interval $[\ell_i,u_i]$ by $[\ell_i-\delta,u_i+\delta]$
with $\delta>0$. The larger planks still cover $K$, so their relative widths, which exceed the $p_i$ by a
constant multiple of $\delta$, add up to at least $1$. Now let $\delta\to0$.}
\Finish{411.316}
\Text{434.375}{\Indent For $n=1$ an array is three numbers, $L$ multiplies their sum by the vector $(1,1,1)$, and \Eq{6.3}
is the inequality \Eq{3.1} of the warm-up.}

\Heading{481.844}{7}{Proof of the inequality for one word}
\Text{501.389}{It remains to prove Proposition~\Th{3}. Fix a word $\sigma$ and drop it from the notation: $H$, $\rho$, $Q=
\prod_i[0,T_i]$, $W$, $A_i$, $A_{ij}$, $B_i$. As in Section~\Sec{5}, consider the integral over the part of the box beyond a
corner $a$,}
\Display{548.433}{F(a)=\int_{a_1}^{T_1}\!\!\cdots\int_{a_n}^{T_n}\rho(x)\dd x_n\cdots dx_1,}
\Text{574.483}{and the integral $J_i(a)$ of $\rho$ over the facet $\{x_i=a_i\}$ of this smaller box. Thus $F(0)=W$ and
$J_i(0)=A_i$. The formula for $H$ makes sense for all $x\in\R^n$, so $F$ is defined for all $a$ near $0$; but
the expansions below hold only for $a\ge0$. The proof has three steps: the derivatives of $F$ at
the corner, the log-concavity of $F$, and the conclusion.}

\Subheading{642.171}{7.1}{The derivatives at the corner}
\Text{660.080}{\rlap{\kern23.999bp\Mark{thm7}}\ink{\textbf{Lemma 7.}}\hspace{1.034em}(a)\enspace \itshape $F$ is continuously differentiable near $0$, and $\partial F/\partial a_i=-J_i$.}
\Part{680.647}{b}{\kern-.3bp For every vector $u\ge0$, as $t\downarrow0$,}
\AtPoint{96.28}{708.581}{\makebox[426.71bp][c]{$\displaystyle
 J_i(tu)=A_i-t\,\Big(B_i u_i+\sum_{j\ne i} A_{ij}u_j\Big)+o(t).$}}
\Text{744.091}{\Proof\kern-.36bp(a) This is the fundamental theorem of calculus in the variable $a_i$; the facet integral $J_i(a)$
depends continuously on $a$ because $\rho$ is continuous and, in the directions of the zero letters,
decays like $e^{-x_j}$.}
\EndPage

\Page{Proof of the inequality for one word}
\Text{78.149}{\hspace*{1.52em}(b) Two things happen to the facet when $t$ grows (compare Figure~\Fig{6}a). First, it shrinks,
because the other lower bounds move from $0$ to $tu_j$. For each $j\ne i$ it loses a slab of thickness
$tu_j$, whose mass is $tu_j A_{ij}+o(t)$ since $\rho$ is continuous; two slabs overlap in a set of mass $O(t^2)$.
Second, the facet moves from $x_i=0$ to $x_i=tu_i$. At a point $x$ of the facet the density changes
from $\rho(x)$ to $\rho(x+tu_i e_i)$, and}
\Display{161.553}{\frac{\rho(x+tu_i e_i)-\rho(x)}{t}\ \longrightarrow\
 -u_i\,\rho(x)\,\partial_i^+ H(x)\qquad(t\downarrow0).}
\Text{185.779}{By (H2) these quotients are bounded by a constant times $\rho(x)$, which is integrable over the
facet. By dominated convergence the second change is $-tu_i B_i+o(t)$.}
\Finish{199.869}

\Text{222.286}{\Indent So $\partial_i F(0)=-A_i$, and the second derivatives of $F$ at the corner, taken from inside the box,
are $B_i$ on the diagonal and $A_{ij}$ off the diagonal. This is the precise form of \Eq{5.2}.}

\Subheading[10.383]{261.791}{7.2}{Log-concavity}
\Text{279.701}{\TheoremHead{Lemma}{8}{}The function $\log F$ is concave near $0$.}
\Text{302.758}{\Indent This is a special case of Prékopa's theorem~\Cite{4}: integrating a log-concave function over
some of its variables leaves a log-concave function of the remaining ones. Here is a short proof
for our situation. It integrates one variable at a time, using the following fact.}

\Text{355.246}{\Named{Lemma}{9}{One variable}Let $\varphi$, $\psi$, $\chi$ be positive continuous functions on $[\alpha,T]$, $[\beta,T]$ and $[\frac{\alpha+\beta}{2},T]$,
where $\alpha,\beta<T$, and let $\Phi=\int\varphi$ and $\Psi=\int\psi$. Then}
\Display{395.047}{\chi\Big(\frac{x+y}{2}\Big)\;\ge\;\sqrt{\varphi(x)\,\psi(y)}
 \quad\text{\itshape for all }x\in[\alpha,T],\;y\in[\beta,T]
 \qquad\Longrightarrow\qquad \int\chi\;\ge\;\sqrt{\Phi\,\Psi}\,.}

\Diagram{8}{411.974}
\Caption{539.091}{8}{The proof of Lemma~\Th{9}. The points $x(t)$ and $y(t)$ cut off the same fraction $t$ of the masses
$\Phi=\int\varphi$ and $\Psi=\int\psi$, and their midpoint $w(t)$ sweeps the interval on which $\chi$ is defined.}

\Text{581.787}{\Proof For $0\le t\le1$ define $x(t)$ and $y(t)$ by}
\Display{609.774}{\int_\alpha^{x(t)}\varphi=t\,\Phi,\qquad \int_\beta^{y(t)}\psi=t\,\Psi}
\Text{637.232}{(Figure~\Fig{8}). These functions increase from $\alpha$ and $\beta$ to $T$, and $x'=\Phi/\varphi(x)$, $y'=\Psi/\psi(y)$. Their
midpoint $w=\frac12(x+y)$ increases from $\frac12(\alpha+\beta)$ to $T$, and $w'=\frac12(x'+y')\ge\sqrt{x'y'}$. Changing
variables,}
\Display{691.439}{\int\chi=\int_0^1\chi(w(t))\,w'(t)\dd t
 \ \ge\ \int_0^1\sqrt{\varphi(x)\,\psi(y)}\,\sqrt{x'y'}\;dt
 =\int_0^1\sqrt{\Phi\Psi}\;dt=\sqrt{\Phi\Psi}.}
\Finish{691.439}

\Text{717.053}{\hspace*{0pt}\mbox{\itshape Proof of Lemma~\Th{8}.}\enspace By (H3) each zero letter contributes the factor $e^{-a_i}$ to $F(a)$, whose logarithm
is linear. So we may assume that $\sigma$ has no zeros; all upper limits are then equal to $T$. For
$k=0,1,\ldots,n$ let $F_k$ be the function obtained from $\rho$ by integrating the first $k$ variables only:}
\Display{772.501}{F_k(a_1,\ldots,a_k,x_{k+1},\ldots,x_n)
 =\int_{a_1}^T\!\!\cdots\int_{a_k}^T\rho(x_1,\ldots,x_n)\dd x_k\cdots dx_1.}
\EndPage

\Page{Proof of the inequality for one word}
\Text{78.149}{So $F_0=\rho$ and $F_n=F$. We claim that every $F_k$ satisfies}
\Equation{109.143}{7.1}{F_k\Big(\frac{P+P'}{2}\Big)\ \ge\ \sqrt{F_k(P)\,F_k(P')}}
\Text{137.214}{for all points $P$, $P'$ of its domain, which consists of the points with $a_1,\ldots,a_k<T$. For $k=0$
this is the convexity of $H$. Suppose it holds for $F_k$, and let $P=(a,\alpha,\xi)$ and $P'=(b,\beta,\xi')$ be
two points in the domain of $F_{k+1}$, where $a,b$ stand for the first $k$ coordinates and $\xi,\xi'$ for the
last $n-k-1$. Put}
\Display{208.333}{\varphi(x)=F_k(a,x,\xi),\qquad\psi(y)=F_k(b,y,\xi'),\qquad
 \chi(w)=F_k\Big(\frac{a+b}{2},\,w,\,\frac{\xi+\xi'}{2}\Big).}
\Text{235.730}{Then \Eq{7.1} for $F_k$ is the hypothesis of Lemma~\Th{9}, and its conclusion is \Eq{7.1} for $F_{k+1}$ at the points
$P$, $P'$, because $F_{k+1}(P)=\int_\alpha^T\varphi$, $F_{k+1}(P')=\int_\beta^T\psi$ and
$F_{k+1}(\frac{P+P'}2)=\int_{(\alpha+\beta)/2}^T\chi$. Finally, $F=F_n$
is positive and continuous, and for such functions the midpoint inequality \Eq{7.1} implies that
$\log F$ is concave.}
\Finish{279.470}

\Subheading[11.43]{304.889}{7.3}{Conclusion}
\Text{322.798}{\hspace*{0pt}\mbox{\itshape Proof of Proposition~\Th{3}.}\enspace Put $\Lambda=-\log F$. By Lemmas~\Th{7}(a) and~\Th{8} this function is convex and
continuously differentiable near $0$, with gradient}
\Display{366.860}{G=\Big(\frac{J_1}F,\ldots,\frac{J_n}F\Big).}
\Text{394.879}{A convex function lies above its tangent planes: $\Lambda(b)\ge\Lambda(a)+G(a)\cdot(b-a)$, and the same
with $a$ and $b$ exchanged. Adding the two inequalities shows that the gradient is monotone,}
\Display{434.020}{\big(G(a)-G(b)\big)\cdot(a-b)\ \ge\ 0.}
\Text{459.070}{\Indent Let $v\in\R^n$. We cannot differentiate $F$ twice along the line $t\mapsto tv$, because for $t>0$
the point $tv$ may have negative coordinates. Instead split $v=v^+-v^-$ into its positive and
negative parts, $v_i^+=\max(v_i,0)$ and $v_i^-=\max(-v_i,0)$, and apply the monotonicity to the two
points $a=tv^+$ and $b=tv^-$, which have nonnegative coordinates (Figure~\Fig{6}b). Since $a-b=tv$,}
\Equation[-.001]{526.393}{7.2}{v\cdot\big(G(tv^+)-G(tv^-)\big)\ \ge\ 0\qquad\text{for small }t>0.}
\Text{551.443}{Now expand $G$. Let $A=(A_1,\ldots,A_n)$ and let $M$ be the symmetric matrix with entries $M_{ii}=B_i$
and $M_{ij}=A_{ij}$ for $i\ne j$. By Lemma~\Th{7}, for every $u\ge0$,}
\Display{590.584}{F(tu)=W-t\,A\cdot u+o(t),\qquad J(tu)=A-t\,Mu+o(t),}
\Text{615.634}{and therefore}
\Display{632.781}{G(tu)=\frac{J(tu)}{F(tu)}=\frac{A}W
 -\frac{t}W\Big(Mu-\frac{A\cdot u}W\,A\Big)+o(t).}
\Text{659.382}{The coefficient of $t$ is linear in $u$. So subtracting the expansions for $u=v^+$ and $u=v^-$ gives}
\Display{689.495}{G(tv^+)-G(tv^-)=-\frac{t}W\Big(Mv-\frac{A\cdot v}W\,A\Big)+o(t).}
\Text{716.985}{Insert this into \Eq{7.2}, divide by $t/W$ and let $t\downarrow0$:}
\Display{748.817}{-\,v\cdot Mv+\frac{(A\cdot v)^2}W\ \ge\ 0.}
\Text{776.252}{This is \Eq{5.1}.}
\Finish{776.252}
\EndPage

\Page{References}
\Heading[13.055]{80.245}{8}{Remarks}
\Text{99.790}{\Lead{What was used where}The body and the planks entered only through the three facts of
Section~\Sec{2}. Fact (A) gave Proposition~\Th{4}(b), fact (B) gave Proposition~\Th{4}(c), and fact (C), together
with the convexity of $K$, gave Proposition~\Th{2}. Proposition~\Th{3} used only that each $H_\sigma$ is convex.
The rest is the algebra of Section~\Sec{6}: line sums make the mixed terms squares, and the array of
Lemma~\Th{6} removes the intermediate words.}

\Text{185.507}{\Lead{A quantitative form}The cover was used only in the last step. For arbitrary planks of
positive width, \Eq{6.3} says that}
\Display{229.640}{\sum_{\omega\in\Omega}\frac{1}{W_\omega(T)}
 \ \ge\ \frac{1}{p_1+\cdots+p_n}-1\qquad \text{for every } T>0.}
\Text{263.126}{So if the relative widths add up to less than $1$, some integral $W_\omega(T)$ stays bounded as $T\to\infty$:
the search for a point beyond the sides chosen by $\omega$ does not fail.}

\Text{306.570}{\Lead{Notation}The main symbols, and the sections in which they are introduced.}
\AtPoint{75.361}{320.488}{\rule{444.553bp}{.868bp}}
\NotationRow{333.113}{Symbol}{Meaning}{Section}
\AtPoint{75.361}{339.637}{\rule{444.553bp}{.542bp}}
\NotationRow{352.263}{$p_i$}{the relative width of the $i$-th plank}{\Sec{1}}
\NotationRow{365.940}{$\theta_i$}{the position across the $i$-th plank, in plank widths; $P_i=\{0\le\theta_i\le1\}$}{\Sec{2}}
\NotationRow{379.616}{$Y_{i,s}$, $t_{i,s}$}{the function of the plank for the letter $s\in\{-,0,+\}$, and its maximum over $K$}{\Sec{2}}
\NotationRow{393.293}{$\sigma$, $\zeroword$, $\omega$}{a word; the zero word; a complete word (one without zeros)}{\Sec{4}}
\NotationRow{406.970}{$\sigma^{\,i\leftarrow s}$}{the word $\sigma$ with its $i$-th letter replaced by $s$}{\Sec{4}}
\NotationRow{420.646}{$H_\sigma$, $\rho_\sigma$}{$H_\sigma(x)=\max_K\sum_i x_i Y_{i,\sigma_i}$, and the density $\rho_\sigma=e^{-H_\sigma}$}{\Sec{4}}
\NotationRow{434.323}{$Q_\sigma$, $W_\sigma$}{the box of the word, and the integral $W_\sigma=\int_{Q_\sigma}\rho_\sigma$}{\Sec{4}}
\NotationRow{449.079}{$A_i$, $A_{ij}$}{the integrals of $\rho_\sigma$ over the faces $\{x_i=0\}$ and $\{x_i=x_j=0\}$ of the box}{\Sec{5}}
\NotationRow{462.755}{$B_i$}{the integral of $\rho_\sigma\,\partial_i^+H_\sigma$ over the facet $\{x_i=0\}$}{\Sec{5}}
\NotationRow{476.432}{$F_\sigma(a)$}{the integral of $\rho_\sigma$ over the part of the box with $x\ge a$}{\Sec{5}, \Sec{7}}
\NotationRow{490.109}{$g$, $D_i g$, $Lg$}{an array; its sums along the $i$-lines; the array $\sum_i A_i\,D_i g$}{\Sec{6}}
\NotationRow{503.785}{$r$}{the array with $1$ at $\zeroword$, $(-1)^{n+1}$ at the complete words and $0$ elsewhere}{\Sec{6}}
\AtPoint{75.361}{510.635}{\rule{444.553bp}{.868bp}}

\AtPoint{72.284}{539.413}{\Large\bfseries\color{ink}References}
\Reference[12.688]{558.667}{1}{E.~Bakaev and A.~Yehudayoff, \emph{A note on the affine plank conjecture}, arXiv:2602.20290 (2026).}
\Reference{580.066}{2}{K.~Ball, \emph{The plank problem for symmetric bodies}, Invent.\ Math.\ \textbf{104} (1991), 535--543.}
\Reference[14.167]{601.466}{3}{T.~Bang, \emph{A solution of the “plank problem”}, Proc.\ Amer.\ Math.\ Soc.\ \textbf{2} (1951), 990--993.}
\Reference{622.866}{4}{A.~Prékopa, \emph{On logarithmic concave measures and functions}, Acta Sci.\ Math.\ (Szeged) \textbf{34} (1973),
335--343.}
\EndPage
\end{document}